\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype,graphicx}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\dd}{\,d}
\newcommand{\EE}{\mathbb E}
\newcommand{\ii}{\mathrm i}
\newcommand{\kap}{\varkappa}
\newcommand{\KK}{\mathbf K}
\newcommand{\av}[1]{\langle #1\rangle}

\title{A Szeg\H{o}-type law for individual small eigenvalues\\[3pt]\large Equilibrium measures and the Dirichlet problem on an annulus}
\author{Sultan Zhanakhmetov}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Which part of a positive weight is seen by one exponentially small eigenvalue? We prove a Szeg\H{o}-type law for individual levels of weighted Cauchy and Hankel matrices and for squared singular values of row-weighted Fourier blocks. For analytic log weights the shift on the logarithmic scale is a harmonic average plus half the derivative of an annular Dirichlet energy divided by $N$, with error $O(N^{-2})$ uniformly on compact subsets of the regular interior regime.
\end{abstract}
\section{Which samples determine one small eigenvalue?}
Consider a square block of the discrete Fourier transform. If the gains of the retained rows change, which gains matter most for its $k$th singular value? The answer depends on $k$. Even if two weights have the same average effect on one level, their first finite-size corrections can be different. We study this distinction for three families whose individual small eigenvalues are hard to estimate by absolute perturbation bounds.

Our Szeg\H{o}-type law concerns the interior exponential regime with a single weight and one regular band per prescribed group. A free choice of filling, a band transition or an endpoint requires additional analysis. We obtain relative asymptotics for the weight response, without requiring an absolute formula for the unweighted level.

\subsection{A Fourier example}
Take $80$ consecutive rows and columns of the unitary Fourier matrix of order $320$. Multiply row $j$, starting at zero, by $\sqrt{1+3((j+1/2)/80)^2}$. For level $64$, the change in the logarithm of the squared singular value is $0.575188927$ in a high-precision computation. Our leading prediction is $0.576827410$. The first correction is $-0.13128044/80$, bringing the prediction to $0.575186405$. The remaining error is about $2.5\cdot10^{-6}$.

Where do these numbers come from? The selected rows form an arc on a circle. In the associated particle model some parts of that arc are completely occupied in the limit. Describing the missing particles there leaves two separated bands. The first contains the holes and the second contains particles outside the selected arc. The complement of the bands is conformally an annulus. One boundary carries the log weight, the other carries zero data.
\begin{figure}[ht]
\centering\includegraphics[width=.96\linewidth]{annulus.pdf}
\caption{Fourier geometry at $N/M=1/4$ and the limiting fraction $s=0.8$. The marks at $\pm a$ delimit the selected arc. The right panel scales the outer radius to one. The inner radius is $e^{-\kap}\simeq0.04465$. The spokes have equal angular spacing. The finite example above uses $s_{64}=0.79375$.}
\label{fig:example}
\end{figure}

Averaging the log weight in the angle of this annulus gives the leading shift. The nonconstant modes have a harmonic extension across the annulus. Differentiating its energy as the level moves produces the correction. Our objective is to justify both operations at the resolution of a single index.

\subsection{Models and coordinates}\label{coordinates}
Eigenvalues are ordered from the largest and indexed from one. Matrix rows and columns start at zero. Let $s_k=(k-1/2)/N$ and write
\[
 g_k(b)=\log\frac{\lambda_k[b]}{\lambda_k[0]},\qquad w=e^b.
\]
For a Fourier block $\lambda_k$ is the square of a singular value. For a coefficient of order $m$ we instead write $s=m/N$. We will see exactly where the half step enters.

For each model we specify a probability $\mu_s$ on an interval $[l_s,r_s]$ in a physical coordinate $x$. Its cumulative mass is the angle in units of $\pi$ on one bank of the interval:
\[
 \theta_s(x)=\pi\mu_s([l_s,x]),\qquad 0\le\theta_s(x)\le\pi .
\]
Let $x_s$ be the inverse, and let $\xi(x)$ denote the argument of the log weight. Form the even $2\pi$-periodic extension of $b(\xi(x_s(\theta)))$ from $[0,\pi]$. Its Fourier coefficients are
\begin{equation}\label{modes}
 b_j(s)=\frac1\pi\int_0^\pi b(\xi(x_s(\theta)))\cos(j\theta)\dd\theta,\qquad
 b_0(s)=\int b\circ\xi\dd\mu_s .
\end{equation}
Reversing the bank changes $b_j$ by $(-1)^j$ and preserves the formula below. We call $\theta_s$ the harmonic angle because its differential is the flux of a unit charge between the two boundaries. Section~\ref{gas} proves this interpretation. The next definitions also allow direct computation without a conformal mapping algorithm.

\paragraph{Cauchy.}
Let $x_i=z((i+1/2)/N)$, $d_i=z'((i+1/2)/N)/N$, where $z$ is real analytic, $z(0)\ge0$, and $z'>0$ on $[0,1]$. The entries are
\[
 \frac{\sqrt{d_id_j}\,e^{(b(x_i)+b(x_j))/2}}{x_i+x_j}.
\]
Set $\gamma=z_*dt$ and $G(x,y)=\log|(x+y)/(x-y)|$. Assume $(2G\gamma)''<0$ on the open grid interval and the regular grid conditions in Section~\ref{cau}. Minimize $G[\nu,\nu]$ for $0\le\nu\le\gamma$ and mass $s$. Write $[u,v]$ for the support of the unoccupied measure $\gamma-\nu_s$. Take $\xi(x)=x$ and
\[
 d\mu_s=\frac{dx}{Z_s\sqrt{(x^2-u^2)(v^2-x^2)}},\quad u<x<v,\qquad
 \kap=G\mu_s(u),
\]
where $Z_s$ normalizes the mass. The second boundary is the imaginary axis.

\paragraph{Hankel.}
The entries are $\int_0^1 x^{i+j}e^{b(x)}dx$. For $0<M_0<1$ take the positive solution $X=X(M_0,x)$ of
\[
 (1-x)X^2+xX^4=M_0,\qquad
 \int_0^1 X\dd\alpha=s,\qquad d\alpha=\frac{dx}{\pi\sqrt{x(1-x)}} .
\]
The last condition determines $M_0$. On $[0,1]$ use $\xi(x)=x$ and
\[
 d\mu_s=\partial_s X\dd\alpha,\qquad
 \kap=\frac{d\sqrt{M_0}}{ds}\int_0^{\pi/2}\frac{dt}{\sqrt{1-M_0\sin^4t}} .
\]
The opposing boundary is the occupied part of the circle in the moment representation.

\paragraph{Fourier.}
Retain $N$ consecutive rows and columns of the unitary discrete Fourier matrix of order $M\ge2N$. Multiply row $j$ by $e^{b((j+1/2)/N)/2}$. Keep the actual value $a=\pi N/M$ in every formula and put $c=\cos a$. Determine $0<E<1-c^2$ by
\begin{align*}
 A_+&=c+E/(1+c),& A_-&=c-E/(1-c),\\
 x_H&=\arccos A_+,& x_J&=\arccos A_-,\\
 s&=1-\frac{1}{a\pi}\int_0^{x_H}
 \arccos\left(\frac{E}{\cos x-c}-c\right)dx .
\end{align*}
Here $x$ is an angle on the original circle. It is generally different from $\theta_s$. Put
\[
 v_a(x)=\sin a\sqrt{|(\cos x-A_+)(\cos x-A_-)|},\qquad
 T=\int_0^{x_H}\frac{dx}{v_a(x)}.
\]
On $[-x_H,x_H]$ take
\[
 \xi(x)=\tfrac12+x/(2a),\qquad
 d\mu_s=\frac{dx}{2T v_a(x)},\qquad
 \kap=\frac{\pi}{2T}\int_{x_H}^{x_J}\frac{dx}{v_a(x)}.
\]
The second boundary is the exterior arc through $-1$ in Figure~\ref{fig:example}.

\subsection{Main result}
Write $\tau=2\kap$. Our convention for the annulus is $1<|w_{\rm ann}|<e^\kap$. Its conformal modulus in the normalized convention is $\kap/(2\pi)$. In the Cauchy model we take the half-plane before reflection. This convention fixes a factor of two.

\begin{theorem}[Individual spectral shifts]\label{main}
For Fourier blocks the weight acts on the rows alone. Take any of the three matrices just defined, with $b_j$ given by \eqref{modes}. On the Cauchy band use the probability proportional to $dx/\sqrt{(x^2-u^2)(v^2-x^2)}$, on the Hankel interval use $\partial_s X\dd\alpha$, and on the Fourier hole arc use $dx/(2T v_a)$. In each case $\theta_s$ runs from $0$ to $\pi$ as the cumulative mass runs from $0$ to $1$.

For $b$ real analytic on a neighborhood of the closed weight interval, put
\[
 \mathcal E_s(b)=\sum_{j\ge1}j\coth(j\kap(s))|b_j(s)|^2 .
\]
Then
\[
 \boxed{\displaystyle g_k(b)=b_0(s_k)+\frac{\partial_s\mathcal E_s(b)|_{s=s_k}}{2N}
 +O(N^{-2}).}
\]
The derivative holds the harmonic angle and the grid parameters fixed. In the same range,
\[
 \log\frac{\lambda_k[0]}{\lambda_{k+1}[0]}=2\kap(k/N)+O(N^{-1}).
\]
Uniformity is on compact subsets of $0<s<1$ for Cauchy and Hankel, and compact subsets of $0<a\le\pi/2,\ a/\pi<s<1$ for Fourier. For continuous $b$ the shift is $b_0(s_k)+o(1)$ there.
\end{theorem}

The continuous assertion follows by uniform approximation. If $\|b-\widetilde b\|_\infty\le\epsilon$, the two moment forms are ordered within factors $e^{\pm\epsilon}$. For a diagonal congruence, pass to the equal nonzero spectra of $DD^*$ and $D^*D$ to put the diagonal inside the form. Minimax now gives the same bound for the ratios of ordered eigenvalues. A probability average changes by at most $\epsilon$.

For fixed boundary data, as $\kap\to\infty$ the quadratic form tends to $\sum_{j\ge1}j|b_j|^2$ by dominated convergence, the Fourier form in the strong Szeg\H{o} theorem. Along moving bands the data themselves may change. The product law in Proposition~\ref{products} explains why one half of the energy occurs before differentiation.

\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Model & Angle on one bank & Width $\kap$ & Average $b_0$\\\midrule
Cauchy, Sec.~\ref{cau} & $\pi\int_u^x d\mu_s$ & $G\mu_s(u)$ & $\int b\,d\mu_s$\\
\addlinespace[5pt] Hankel, Sec.~\ref{han} & $\pi\int_0^x\partial_s X\,d\alpha$ & $\frac{d\sqrt{M_0}}{ds}\int_0^{\pi/2}\!\frac{dt}{\sqrt{1-M_0\sin^4t}}$ & $\partial_s\int bX\,d\alpha$\\
\addlinespace[5pt] Fourier, Sec.~\ref{four} & $\frac\pi2+\frac\pi{2T}\int_0^x dy/v_a(y)$ & gap integral \eqref{width} & $\int b\circ\xi\,d\mu_s$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Why the hyperbolic cotangent occurs}
There is a perturbative way to anticipate the result. It also indicates the precision lost by taking a pointwise limit of eigenvectors. Write the weighted problem on the space carrying the weight as $e^{zb/2}K e^{zb/2}$. For Fourier use the row Gram matrix. For moments let $A$ send coefficients to their polynomial in $L^2[0,1]$ and use $K=AA^*$, preserving all positive eigenvalues. Put $b_{kl}=\langle f_k,b f_l\rangle$ in an orthonormal eigenbasis of $K$.

For a simple positive eigenvalue put $g(z)=\log(\lambda_k[zb]/\lambda_k[0])$. Differentiating the eigenvector equation, with the derivative of the vector orthogonal to $f_k$, gives
\[
 g'(0)=b_{kk},\qquad g''(0)=
 \sum_{l\ne k}|b_{kl}|^2\frac{\lambda_k+\lambda_l}{\lambda_k-\lambda_l}.
\]
Indeed the first derivative of the matrix has entries $(\lambda_k+\lambda_l)b_{kl}/2$, and the diagonal of its second derivative is $\sum_l(\lambda_k+\lambda_l)|b_{kl}|^2/2$. Combining these with the eigenvector derivative and subtracting $b_{kk}^2$ gives the formula. The sum includes the kernel of $K$. For moments its contribution is $\|\operatorname{proj}_{\ker K}bf_k\|^2$.

Suppose heuristically that the pair with indices $k,k+j$ samples $|b_j|^2$ and a log gap $j\tau$ at the midpoint of the pair. Write $A_j(s)=\coth(j\tau(s)/2)|b_j(s)|^2$. The pair below and the pair above then contribute together
\[
 A_j(s_k+j/(2N))-A_j(s_k-j/(2N))
 \simeq (j/N)A_j'(s_k).
\]
This explains the derivative and the factor $1/2$ in Taylor's formula. The origin of the index scale $s_k$ itself is the centering of two adjacent coefficients in Section~\ref{extract}.

\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$N$ & $k$ & $g'(0)$ & $g''(0)/2$ & sum & $g(1)$\\\midrule
80&64&0.576828573&$-0.001641292$&0.575187281&0.575188927\\
120&96&0.576626921&$-0.001098036$&0.575528884&0.575529621\\
\bottomrule
\end{tabular}
\end{center}
Here $M=4N$ and $b(t)=\log(1+3t^2)$. The predictions for the fourth column are $-0.001641005$ and $-0.001097952$. Entries are rounded separately.

This calculation is explanatory. Pointwise convergence at each fixed offset does not justify the difference to order $1/N$, the sum over offsets or the Taylor remainder at $z=1$. For instance adding $N^{-1}I$ to a test operator preserves its limiting entries and all unweighted gaps but changes the shift by $1/N$. A local criterion would need finer control. The coefficient estimates below avoid these requirements.

\subsection{Prior work and the question addressed here}
There are two separate histories behind the calculation. One concerns the singular values of structured matrices. Widom and Wilf \cite{ww} studied the small eigenvalues of large Hankel matrices. Schechter's inversion formula \cite{sch} and the displacement bounds of Beckermann and Townsend \cite{bt} give algebraic and quantitative information for Cauchy matrices. Slepian's discrete concentration problem \cite{slepian} and its periodic counterpart \cite{xu} explain the role of retained time and frequency windows. For finite Fourier blocks, see \cite{barnett,shah} on conditioning, \cite{dir} on computation, and \cite{zhu} on the spectral distribution. A bound for an extreme singular value does not determine the change in a numbered level under a nonconstant weight.

Widom's strong limit theorem for a circular arc \cite{widarc} treats a symmetric symbol supported on one arc and uses a Szeg\H{o} factor for transformed data. Its determinant comparison does not directly give a fixed-filling correction for one numbered singular value.

The other history concerns fluctuations of particle systems. Johansson \cite{joh} studied linear statistics for Hermitian ensembles. The one-cut and multi-cut expansions of Borot and Guionnet \cite{bg,multi} and the analytic interaction extension of Borot, Guionnet and Kozlowski \cite{bgk} supply the relevant fixed-filling framework. In \cite[Eq.~(1.26), p.~15]{multi} the leading connected two-point function, multiplied by $\beta/2$ and completed by the double pole $1/(x_1-x_2)^2$, gives the fundamental bidifferential after multiplication by $dx_1dx_2$. Its $A$-periods vanish. This is closely related to the zero flux condition used here. We derive the annulus formula with its normalization below. We make no priority claim for Gaussian fluctuations, the use of Dirichlet energy, or the Fourier multiplier of the Dirichlet-to-Neumann map.

For discrete ensembles, Borot, Gorin and Guionnet \cite{bgg} allow saturated intervals. There is a distinct issue for the present circle lattice. For two particles in the same group with $\theta_{hh}=1$, their pair weight in (2.8) is $(\ell_j-\ell_i)^2/N^2$ by the gamma recurrence. Our particles interact by squared chords. The ratio cannot be absorbed into single-site weights, as shown in Section~\ref{four}. This is why our proof uses a quadrature argument followed by the continuous expansion.

Earlier papers in the series give the moment law \cite{moment}, a two-sided leading Fourier law \cite{fourier}, and a Cauchy comparison using a singular integral \cite{cauchy}. We use the grid analysis of \cite{grid,cauchy}. The contribution examined here is the passage from a common fixed-filling response to a numbered eigenvalue, with the same energy normalization in three geometries. In particular we derive the first correction for one Fourier weight and give a direct comparison with the independent spacing expression in \cite{fourier}. We do not infer a two-weight correction from this argument.

\subsection{Guide to the proof}
First, Section~\ref{extract} locates a zero by its winding number. A symmetry removes a possible first-order error. Next, Section~\ref{gas} obtains the required coefficient estimates. The applications verify the geometry and normalization separately. Section~\ref{rectangle} checks the Fourier gap without using the new asymptotics. Section~\ref{tests} gives reproducible comparisons.

\begin{center}\small
\begin{tabular}{@{}lp{.71\linewidth}@{}}
\toprule
Notation & Meaning\\\midrule
$N,k,s_k$ & Matrix size, descending index and its midpoint fraction.\\
$E_m[b],s=m/N$ & Elementary symmetric function of order $m$ and coefficient fraction.\\
$F,\tau,\mathsf q$ & Negative leading log energy, $F''=2\kap$ and $\mathsf q=e^{-\tau}$.\\
$\nu_s,\mu_s$ & Equilibrium particles on the active plate and their mass derivative there.\\
$b_j,\mathcal E_s$ & Harmonic Fourier coefficients and quadratic response.\\
$n,\sigma,W,f$ & Gas scale, equilibrium normalized by $n$, leading field and bounded tilt.\\
$\Xi,h_u,Q_u$ & Fluctuation, test vector field and differentiated pair kernel.\\
$\mathcal V,\mathcal D$ & Bilinear fixed-filling covariance and first bias of a linear statistic.\\
$\KK,\mathbf E$ & Complete elliptic integrals, with parameter convention.\\
\bottomrule
\end{tabular}
\end{center}

The restriction to a regular interval is essential to the method. In a problem with several free filling numbers, summation over those integers can produce a leading oscillatory shift \cite{model}. At the birth of a band even the number of particles on a component can stay bounded \cite{birth}. Neither regime is included in Theorem~\ref{main}.

\section{Extracting an individual level}\label{extract}
The starting point is an exact identity for the ordered positive eigenvalues. With $E_0[b]=1$, define the remaining coefficients by
\[
 \sum_{m=0}^N E_m[b]z^m=\prod_{k=1}^N(1+z\lambda_k[b]).
\]
Each $E_m$ is a sum of principal minors. Newton's inequalities make the ratios $E_m/E_{m-1}$ decreasing. This gives control of the entire polynomial from estimates in a short window. We use $s=m/N$ for a coefficient. Write $\Delta^2 f_m=f_{m+1}-2f_m+f_{m-1}$. All coefficient assumptions hold uniformly in a slightly larger compact interval.
\begin{theorem}[Local extraction]\label{ex}
Suppose $\tau>0$ is smooth and
\begin{align}
 \Delta^2\log E_m[0]&=-\tau(s)+O(N^{-1}),\label{curv}\\
 \log(E_m[b]/E_m[0])&=NB(s)+V(s)/2+D(s)/N+O(N^{-2}),\label{tilt}
\end{align}
with smooth coefficients. Then $g_k=B'(s_k)+V'(s_k)/(2N)+O(N^{-2})$. Also $\log(\lambda_k[0]/\lambda_{k+1}[0])=\tau(k/N)+O(N^{-1})$.
\end{theorem}
\begin{proof}
\textbf{Step 1. Center the polynomial at a coefficient ratio.} Let $R=E_k[0]/E_{k-1}[0]$ and substitute $z=-w/R$ in the generating polynomial. Divide by the term of degree $k$. For $|i|\le\log N$ the resulting Laurent coefficients, with the sign separated, are
\[
 A_i=\frac{E_{k+i}[0]}{E_k[0]R^i}
 =e^{-\tau(s_k)J_i}\exp O((1+|i|)^3/N),\qquad J_i=i(i+1)/2 .
\]
This follows by summing \eqref{curv} twice, starting with $A_{-1}=A_0=1$. Newton's inequalities extend the slope attained on each side of the window to the corresponding tail. More precisely, for $L=\lfloor\log N\rfloor$, the outward ratios at both ends are at most $e^{-cL}$ for some fixed $c>0$. On $r\le |w|\le r^{-1}$, $0<r<1$, each additional step then costs at most $e^{-cL}/r$. The first omitted terms are $O(e^{-c'L^2})$. Thus on any fixed compact annulus the tails, even with any fixed power of $i$, are smaller than any inverse power of $N$. With $\mathsf q=e^{-\tau(s_k)}$, Gaussian summation gives an $O(N^{-1})$ error for the series and its first two derivatives compared with
\[
 \Theta(w)=\sum_{i\in\mathbb Z}(-1)^i\mathsf q^{J_i}w^i
 =\prod_{j\ge1}(1-\mathsf q^j)(1-\mathsf q^j w)(1-\mathsf q^{j-1}/w).
\]
\textbf{Step 2. Identify the index.} The factor $1-1/w$ contributes winding number $-1$ inside the unit circle and zero outside. All other variable factors have zero winding on the two circles used here. At radii $e^{-\tau/2}$ and $e^{\tau/2}$ the winding numbers are $-1,0$. The pole at zero has order $k$, so the single zero between these circles corresponds to $\lambda_k$. It lies at $w_*=1+O(N^{-1})$ and its derivative is bounded away from zero. In particular $\lambda_k=R/w_*$, which proves the gap assertion by \eqref{curv}.

\textbf{Step 3. Compare the two roots.} For the weighted polynomial use $R\exp(B'+V'/(2N))$ with derivatives at $s_k$. The extra logarithm in coefficient $i$ is
\[
 B''(s_k)J_i/N+O((1+|i|)^3/N^2).
\]
The same tail argument applies. In the difference at $w_*$ the only possible first-order contribution vanishes, since
$\sum_i(-1)^i J_i\mathsf q^{J_i}=0$ under $i\mapsto-1-i$.
Replacing $A_i w_*^i$ by $\mathsf q^{J_i}$ here costs $O(N^{-2})$ including the prefactor. The weighted root therefore moves by $O(N^{-2})$.
\end{proof}

For comparison, the absolute normalization requires additional information. This is where the Eisenstein series enters.
\begin{proposition}\label{abs}
Suppose
$\log E_m[0]=a_N-N^2F(s)+NG(s)+H(s)+D_0(s)/N+O(N^{-2})$
with smooth functions and $F''=\tau>0$. A term linear in $m$ can also be removed by a common spectral scaling. Then at $s=s_k$
\[
 \log\lambda_k[0]=-NF'+G'+\frac1N
 \left[H'-\frac{F'''}{24}E_2\left(\frac{\ii\tau}{2\pi}\right)\right]+O(N^{-2}),
\quad E_2\left(\frac{\ii\tau}{2\pi}\right)=1-24\sum_{j\ge1}\frac{j}{e^{j\tau}-1}.
\]
\end{proposition}
\begin{proof}
Use the proposed scale with unknown coefficient $C/N$. Put $x=i+1/2$. At $w=1$ the first-order polynomial in the exponent is
$(H'-C)i+G''J_i-F'''(x^3-1/8)/6$.
For $S_p=\sum_i(-1)^i i^p\mathsf q^{J_i}$, symmetry gives $S_2=-S_1$. Differentiating the product for $\Theta$ gives $S_1=\prod_{j\ge1}(1-\mathsf q^j)^3$ and $S_3+S_2=2\mathsf q\,\partial_{\mathsf q}S_1$. Substitution gives the displayed coefficient. The Gaussian and root estimates above apply unchanged.
\end{proof}
The stronger hypothesis of Proposition~\ref{abs} is not required in Theorem~\ref{main}. In particular an unspecified $o(1)$ remainder cannot be differentiated to obtain an individual correction.

\subsection{Products of the first levels}
A sum of the bulk estimates up to $m$ would cross an uncontrolled edge. Instead we compare the elementary symmetric function with its largest summand. This gives a strong Szeg\H{o}-type statement with the normalization of the present problem.

\begin{proposition}\label{products}
In the analytic setting of Theorem~\ref{main}, on the same compact sets at $s=m/N$,
\[
 \prod_{k=1}^m\frac{\lambda_k[b]}{\lambda_k[0]}
 =\exp\{NB(s)+\mathcal E_s(b)/2\}\,(1+O(N^{-1})).
\]
Here $B$ is the integral of the log weight against the occupied measure on the weighted component, including the coordinate change $\xi$.
\end{proposition}
\begin{proof}
For either spectrum put $P_m=\prod_{k\le m}\lambda_k$. A subset $i_1<\dots<i_m$ determines a partition by reading $i_j-j$ in reverse. Its size $r$ counts adjacent moves in the ratio $\prod\lambda_{i_j}/P_m$. By Theorem~\ref{ex} both spectra have adjacent log gaps $\tau(s)+O((|l-m|+1)/N)$ at positions $l$ within a fixed small fraction of $N$ of $m$.

To bound distant moves, split the ratio into pairs of removed indices $i\le m$ and inserted indices $j>m$. Each path from $i$ to $j$ crosses at least $\min(j-i,\lfloor cN\rfloor)$ gaps within that window. Elsewhere all gaps are nonnegative. Since $j-i\le N$, the ratio is at most $e^{-c' r}$. For $r\le\sqrt N$ its log equals $-r\tau(s)+O(r^2/N)$ and every such partition fits. The generating product for partitions converges at $e^{-c'/2}$, so summing the error gives
\[
 E_m/P_m=\prod_{j\ge1}(1-e^{-j\tau(s)})^{-1}+O(N^{-1}).
\]
The common factor cancels in the quotient. Apply \eqref{tilt} with $V=\mathcal E_s$, as verified in the model sections.
\end{proof}

\subsection{Higher orders in the extraction step}
The following observation concerns the coefficient-to-root map only. It requires more input than the two-term comparison theorem.

\begin{proposition}[Quasimodularity of the extraction coefficients]\label{quasi}
Assume a compact-uniform smooth expansion of $\log E_m[0]$ as in Proposition~\ref{abs} to every order, with coefficients independent of $N$ apart from the common normalization. Then each inverse-power coefficient of $\log\lambda_k[0]$ is a polynomial with rational coefficients in derivatives of the input functions and in the normalized Eisenstein series $E_2,E_4,E_6$ at $\ii\tau/(2\pi)$.
\end{proposition}
\begin{proof}
Write $M_p=\sum_{i\in\mathbb Z}(-1)^i(2i+1)^p\mathsf q^{(2i+1)^2/8}$ and $\partial=\mathsf q\,d/d\mathsf q$. Even moments vanish by reflection. Jacobi's product gives $M_1=2\mathsf q^{1/8}\prod_{j\ge1}(1-\mathsf q^j)^3$ and $M_{p+2}=8\partial M_p$. Thus $R_p=M_p/M_1$ satisfies
\[
 R_{p+2}=8\partial R_p+E_2R_p .
\]
Ramanujan's identities \cite{ram} give $12\partial E_2=E_2^2-E_4$, $3\partial E_4=E_2E_4-E_6$, $2\partial E_6=E_2E_6-E_4^2$. In particular
\[
 R_3=E_2,\quad R_5=(5E_2^2-2E_4)/3,\quad
 R_7=(35E_2^3-42E_2E_4+16E_6)/9.
\]
Taylor expand at $s_k$ using $x=i+1/2$ and discard terms independent of $i$ from the exponent. At each new order the unknown log-scale coefficient multiplies $-x$. All remaining terms are polynomials in $x$ with coefficients from earlier orders and derivatives of the smooth input. Dividing the root equation by the first moment therefore uses only the ratios above and integer powers of two. For each fixed truncation the window in Theorem~\ref{ex} has the same superpolynomial tail. Taylor errors on it are bounded by the next power times a fixed polynomial in $|i|$ times a Gaussian, using one extra input order. The simple-root estimate transfers this error to the log scale.
\end{proof}

\section{A fixed-filling calculation}\label{gas}
The algebraic entry point for Gram matrices is the basic composition formula \cite{karlin}. For $L_{ij}=\int f_i\overline{f_j}\,d\mu$ and $|I|=m$,
\[
 \det L_{I,I}=\frac1{m!}\int |\det(f_i(x_j))_{i\in I,1\le j\le m}|^2\prod_j d\mu(x_j).
\]
This follows by expanding and permuting the integration labels. In the two Gram applications we apply it to the full generating determinant, so consecutive powers produce a Vandermonde. Arbitrary selected powers may leave an extra symmetric factor. A pair factorization alone gives no estimate of localization or regularity.

Here are the analytic inputs used below. The two-component case consists of disjoint compact real intervals in arclength coordinates, mapped to a line segment or circular arcs by $Z$. Write $\epsilon_i=\pm1$ for the sign on component $i$ and set
\[
 K(x,y)=\epsilon_i\epsilon_j\log|Z(x)-Z(y)|,\quad
 K_{\rm reg}=K-\log|x-y|,\quad r(x)=K_{\rm reg}(x,x).
\]
We use separate real coordinates with disjoint ranges. We also allow one component with $K=\log|(x-y)/(x+y)|$ on a positive interval. The reference volume is $e^{r(x)}dx$. In particular it is $dx/(2x)$ in the one-component case. This diagonal normalization matters.

Let $n$ be the scale, $n_i$ the fixed label counts of order $n$, and $\sigma$ the maximizing measure of masses $n_i/n$ for
$K[\sigma,\sigma]+\sigma(W)$, with analytic field $W$. For labelled variables use the exponent
\[
 \sum_{i\ne j}K(x_i,x_j)+n\sum_i W(x_i)+\sum_i f(x_i).
\]
Assume one band per component, strict level inequalities off the bands, and analytic positive density factors multiplying a square root at soft ends or an inverse square root at fixed hard ends. Parameters vary in compact regular families with smoothly moving endpoints and factors. Opposite components stay separated. Denote the associated integral by $Z_n(f)$. Here $K[\sigma,\sigma]=\iint K(x,y)\dd\sigma(x)\dd\sigma(y)$. We integrate against the product of the reference volumes with exactly $n_i$ variables on component $i$. No combinatorial factor enters this labelled integral.

\subsection{The response to a boundary value}
On the sphere cut along the two bands, let a unit transfer charge have constant potentials on the two bands, with difference $\kap>0$ and charges $+1,-1$. The logarithmic potential minus its inner value, together with its harmonic conjugate, exponentiates to a conformal map onto $1<|w|<e^\kap$. Indeed the period is $2\pi$ by flux, the map is proper, and the boundary degree is one. For the one-component Green kernel take the right half-plane slit along the band and use zero potential on the imaginary axis. Reflection gives the same flux argument. The relevant width is that of this half-domain.

For a test $u$, prescribe $\epsilon_i u$ on each slit, subtracting each circular mean separately. In the half-plane prescribe zero on the outer boundary. Let $\mathcal A$ be the harmonic extension. Define $\beta_u$ by multiplying the sum of the two normal derivatives of $\mathcal A$ into the domain by $\epsilon_i/(4\pi)$ in arclength. For the half-plane take $\epsilon_i=1$. The absence of the zero mode gives zero mass on each slit. The distributional Laplacian gives
$2K\beta_u=u-\mathrm{const}_i$ on each band, using odd reflection across the imaginary axis in the Green case. Put
\[
 h_u(x)=-\frac{\int_{\rm left}^x d\beta_u}{d\sigma/dx},\quad
 Q_u=(h_u(x)\partial_x+h_u(y)\partial_y)K(x,y).
\]
Since $\beta_u=-(h_u\sigma)'$, integration by parts and stationarity give
\begin{equation}\label{inverse}
 2Q_u\sigma+h_u W'=u-\mathrm{const}_i,\qquad
 \mathcal V(u,v)=-\sigma(h_u v')=-\beta_u(v).
\end{equation}
The first identity extends analytically past a soft endpoint for the combined expression. The second is the polarized Dirichlet integral divided by $4\pi$. For data on the inner slit alone separation of variables gives
\begin{equation}\label{dir}
 \mathcal V(u,u)=\sum_{j\ge1} j\coth(j\kap)|u_j|^2 .
\end{equation}
Indeed mode $j$ continues by $\sinh(|j|(\kap-r_0))/\sinh(|j|\kap)$ at log radius $r_0$. Both banks and both signs of the frequency are included. An additive constant on a component has zero cost.

The next lemma permits integration by parts at a fixed hard wall. It also explains why repeated differentiation can be carried out in the original coordinate.
\begin{lemma}[Endpoint regularity]\label{reg}
For bounded analytic tests on fixed tubes around the bands, $h_u$ is analytic on smaller tubes. It vanishes at a hard endpoint. The divided kernel $Q_u$ is analytic on smaller product tubes.
\end{lemma}
\begin{proof}
In the local coordinate $v=\sqrt{|x-e|}$ at an end $e$, reflection straightens the slit. The two banks contribute an even analytic sum divided by $2v$. Analyticity of the normal derivative in angle follows from the Fourier multipliers $-|j|\coth(|j|\kap)$ and $|j|/\sinh(|j|\kap)$ on a smaller strip. The integral of this density is $v$ times an analytic function of $v^2$, also at the right end by zero mass. Division by the equilibrium density leaves an analytic function, with an additional factor $v^2$ at a hard end. Finally the only singular term in $Q_u$ is the divided difference of $h_u$. Uniformity follows by compactness in the local coordinates. In the applications the boundary angle is the integral of the transfer density, with nonzero analytic derivative in the square-root coordinate.
\end{proof}

\subsection{Concentration and the treatment of the walls}
Write $\Xi=\sum_{i=1}^{\sum n_j}\delta_{x_i}-n\sigma$. All tilts in probability statements are real. Tests in moment identities can be complex by multilinearity. An endpoint of the integration interval is called a wall. A hard endpoint belongs to the band itself. We leave a fixed margin between each soft endpoint and its wall.

The first estimate can be much weaker than the desired bound. Its purpose is to start a finite iteration without assuming a central limit theorem. We give the details for signed groups because a direct comparison with an ensemble of repelling particles would lose the cross interaction.

\begin{lemma}[Initial moments and localization]\label{initial}
Under the regular assumptions of this section, for fixed $p\ge1$ and uniformly bounded real tilts,
\[
 \|\Xi(u)\|_{L^p}\le C_p\|u\|_{C^1}\sqrt{n\log n}\qquad(n\ge2).
\]
For a fixed closed subinterval at positive distance from the band in its component, the probability that any label belongs to it is $O(e^{-cn})$. Both estimates hold locally uniformly in the parameters, with a uniform positive separation for the second assertion.
\end{lemma}
\begin{proof}
\textbf{Step 1. Compare the exponent with the energy.}
Let $\lambda$ be the signed planar image of the empirical measure divided by $n$, and $\lambda_*$ the signed planar image of $\sigma$. Denote the planar log kernel by $k_{\rm pl}$. Replace each empirical atom by uniform measure of the same signed mass on a circle of radius $\delta=n^{-6}$ around it, obtaining $\widehat\lambda$.

The average of $\log|z-y|$ on a circle centered at $x$ is $\log\max(\delta,|x-y|)$. Two averages therefore increase, or leave unchanged, every same-sign off-diagonal term. For opposite signs the circles are separated and both averages leave the term unchanged. Each self-term contributes $\log\delta$ before normalization. Consequently
\[
 \sum_{i\ne j}K(x_i,x_j)
 \le n^2 k_{\rm pl}[\widehat\lambda,\widehat\lambda]+O(n\log n).
\]
The equilibrium measure of a ball of radius $t$ is at most $C\sqrt t$, including at hard ends. Thus replacing one argument of the equilibrium potential by its circle average costs at most
\[
 \int_0^\delta \frac{|\lambda_*|(B(x,t))}{t}dt\le 2C\sqrt\delta .
\]
This estimate is uniform in $x$.

\textbf{Step 2. Use fixed masses before smoothing the field.}
Write $\mathfrak d=-k_{\rm pl}[\widehat\lambda-\lambda_*,\widehat\lambda-\lambda_*]$ and $J=K[\sigma,\sigma]+\sigma(W)$. The signed difference has total mass zero, so $\mathfrak d\ge0$ by the planar Dirichlet identity. Expanding the square and using the preceding mixed estimate gives
\[
 \sum_{i\ne j}K(x_i,x_j)+n\sum_i W(x_i)
 \le n^2(J-\mathfrak d)+O(n\log n).
\]
Indeed the remaining linear variation is the integral of $2K\sigma+W$ against the original empirical difference in component coordinates. This function is constant on each band and at most that constant elsewhere in the same component. The mass differences vanish separately. The argument never evaluates $W$ off the real intervals.

For the Green kernel use the odd image under reflection across the imaginary axis. The planar energy of that image is twice the energy for $K=-G$. Use half the planar energy throughout this case. The reflected copies are separated, and the smooth interaction with the reflected diagonal contributes at most $O(n)$ to the comparison.

\textbf{Step 3. Normalize the probability.}
A lower bound for $Z_n(f)$ follows by sampling independently with probability law $\sigma_i/\sigma_i(1)$ on component $i$, where $\sigma_i$ is the restriction of $\sigma$. Jensen's inequality on the band product gives
\[
 \log Z_n(f)\ge n^2J-Cn.
\]
There are only $O(n)$ missing self-pairs in the expectation of the pair sum. Each expected logarithm is finite, and the entropy cost is bounded per label since $t^{-1/2}|\log t|$ is integrable at zero. The tilt and the diagonal density are bounded. Combining these estimates with the volume bound gives
\[
 \Pr(\mathfrak d>t)\le\min(1,\exp(Cn\log n-n^2t)).
\]
Extend the signed test $\epsilon_i u$ to a compactly supported function $\widetilde u$ on disjoint tubes about the components. Its gradient has $L^2$ norm at most $C\|u\|_{C^1}$, by extension along the normal with a smooth cutoff. The identity $\Delta\log|z|=2\pi\delta_0$ and Cauchy--Schwarz give
\[
 |\Xi(u)|\le C\|u\|_{C^1}(n\sqrt{\mathfrak d}+n\delta).
\]
One can first regularize the finite-energy measures and then pass to the limit in the energy identity. In the reflected case use an odd extension with the corresponding factor one half. Integrating the tail, split at $2Cn^{-1}\log n$, proves the moment estimate.

\textbf{Step 4. Exclude distant labels.}
Choose a component $i$ and let $\ell_i$ denote its value of $2K\sigma+W$ on the band. On the closed region to be excluded the level is at most $\ell_i-4\varepsilon$ for some $\varepsilon>0$. Fix all labels except one of this component. Its conditional density relative to the reference volume is proportional to
\[
 \exp\left(nW(x)+f(x)+2\sum_{j\ne i_0}K(x,x_j)\right),
\]
where $i_0$ is the deleted label. Truncating the same-component logarithm from below gives an upper bound. At equilibrium the truncation does not affect points of the excluded region once the cutoff is sufficiently deep. Uniform continuity of the truncated kernel on compact sets therefore bounds the exponent by $n(\ell_i-3\varepsilon)$ for all sufficiently typical remainders.

For the denominator integrate over an interior subinterval of the band with a smooth probability density bounded relative to the volume. Its averaged log kernel is continuous in the remaining point, including on the diagonal. Jensen gives a lower bound $c_0 e^{n(\ell_i-\varepsilon)}$. Both requirements on the remainder involve only finitely many weak tests up to fixed tolerance, by compactness and smooth approximation. The energy tail just proved shows that failure has probability $O(e^{-cn^2})$. Removing one label changes each normalized bounded test by $O(n^{-1})$. Summing the conditional bounds over labels completes the proof.
\end{proof}

\subsection{The loop equation with its diagonal term}
An integration by parts will replace a fluctuation by terms of lower degree and a smaller multiple of one higher degree. The precise diagonal decides whether an unwanted linear term remains in the shift.

\begin{lemma}[Identity for products of tests]\label{identity}
Let $P=\prod_{j=2}^p\Xi(u_j)$, with the empty product equal to one. Write $P_j$ for the product with factor $j$ removed. For $h=h_u$ from \eqref{inverse},
\begin{align}
 \EE_f[\Xi(u)P]={}&\mathcal V(u,f)\EE_f P+
 \sum_{j=2}^p\mathcal V(u,u_j)\EE_f P_j\notag\\
 &-n^{-1}\EE_f\left[(\Xi^{\otimes2}(Q_u)+\Xi(h f'))P+
 \sum_{j=2}^p\Xi(h u_j')P_j\right]+O(e^{-cn}).\label{loops}
\end{align}
The error is uniform for a fixed degree and bounded analytic inputs on fixed common tubes, extended by cutoffs as below.
\end{lemma}
\begin{proof}
\textbf{Step 1. Establish the boundary conditions.}
Use the analytic field on a small neighborhood of each band. At a hard end it is zero by Lemma~\ref{reg}. Near a soft end the field continues across the end. Multiply it by a smooth cutoff that vanishes near the wall and is one on a smaller neighborhood of the entire band. Extend the test functions the same way. Lemma~\ref{initial} bounds the contribution of the modified region by a fixed polynomial in $n$ times $e^{-cn}$. All pair expressions after symmetrization stay bounded there because the extended fields have bounded first derivatives.

\textbf{Step 2. Recover the diagonal.}
Integrate the derivative of $h(x_i)P$ times the full density, summing over labels. The boundary terms vanish. If one works in ordered chambers, the squared Vandermonde also vanishes on their collision faces. Differentiating the pair exponent gives $\sum_{i\ne j}Q_u(x_i,x_j)P$. Near the diagonal,
\[
 Q_u(x,y)=\frac{h(x)-h(y)}{x-y}
  +h(x)\partial_x K_{\rm reg}(x,y)+h(y)\partial_yK_{\rm reg}(x,y).
\]
Consequently
\[
 Q_u(x,x)=h'(x)+h(x)r'(x).
\]
The first term is the Jacobian. The second is the derivative of the reference volume. Their sum turns the off-diagonal sum into the full double integral against $\mathcal L=\sum_i\delta_{x_i}$.

\textbf{Step 3. Collect powers of $n$.}
Before taking expectations the pair and leading field terms, without the common factor $P$, are
\begin{align*}
 Q_u[\mathcal L,\mathcal L]+n\mathcal L(hW')
 ={}&n^2\{Q_u[\sigma,\sigma]+\sigma(hW')\}\\
 &+n\Xi(2Q_u\sigma+hW')+\Xi^{\otimes2}(Q_u).
\end{align*}
The term in braces is zero by the differentiated equilibrium condition on the bands. Equivalently integrate $h(2K\sigma+W)'$ against $\sigma$, with the principal value taken symmetrically. At a hard end the factor $h$ vanishes linearly, so the omitted endpoint strip contributes zero in the limit. The linear term equals $n\Xi(u)$ up to localization error, since $\Xi$ annihilates constants on each component separately.

The other terms are $\mathcal L(h f')P$ and $\sum_{j=2}^p\mathcal L(hu_j')P_j$. Write $\mathcal L=n\sigma+\Xi$ in these terms too. Moving them to the opposite side, dividing by $n$, and using $-\sigma(hv')=\mathcal V(u,v)$ gives \eqref{loops}.
\end{proof}

\subsection{Closing the iteration}
The tests in \eqref{loops} lose some domain of analyticity at every use. We need a finite number of repetitions. The following lemma records how much precision they supply.

\begin{lemma}[Finite iteration and first bias]\label{loop}
For bounded analytic tests and tilts as above, products of up to four centered tests have bounded expectations. Moreover
\begin{align*}
 \EE_f\Xi(u)&=\mathcal V(u,f)+n^{-1}\mathcal D(u,f)+O(n^{-2}),\\
 \mathcal D(u,f)&=-\mathcal V[Q_u]-
 (\mathcal V(\cdot,f)\otimes\mathcal V(\cdot,f))[Q_u]
 -\mathcal V(h_u f',f).
\end{align*}
For a separated test $a(x)b(y)$ the contraction $\mathcal V[a\otimes b]$ means $\mathcal V(a,b)$. The coefficients depend smoothly on the regular parameters.
\end{lemma}
\begin{proof}
\textbf{Step 1. Choose all domains in advance.}
Take the union of the complex tubes of radius $r_0$ about the bands, small enough that distinct components are separate. A unit test is bounded by one in supremum norm there. For $0\le j<8$ choose $0<d_j\le r_j/2$ so that Lemma~\ref{reg} gives uniform bounds on the fields and double kernels on the tubes of radius $d_j$. Set $r_{j+1}=d_j/8$. Compactness permits these choices uniformly in a local family. No limit in the number of radii is taken.

On a product of two components write the double kernel as
\[
 Q_u(x,y)=\frac1{(2\pi\ii)^2}\int_{\Gamma_1}\int_{\Gamma_2}
 \frac{Q_u(z,w)}{(z-x)(w-y)}\dd w\dd z,
\]
where each contour runs at distance $d_j/2$ from the corresponding band. The separated factors have uniformly bounded norms on the next tubes. The same conclusion for $h_u f'$ and $h_u u_i'$ follows from the Cauchy derivative estimate. On the real intervals use cutoffs equal to one within $r_{j+1}/2$ of the bands. Differences of extensions cost exponentially little by Lemma~\ref{initial}, also when a product contains $O(n^p)$ terms. This justifies the use of contractions and changing contours in consecutive equations.

\textbf{Step 2. Propagate a bound.}
Let $M_p(r)$ be the supremum of the absolute value of the expectation of a product of $p$ centered unit tests on the tubes of radius $r$. The absolute value is outside the expectation. Put $M_0=1$, and omit terms with negative indices. By \eqref{loops},
\[
 M_p(r_j)\le C_j\left(M_{p-1}+M_{p-2}
       +n^{-1}(M_{p+1}+M_p+M_{p-1})+e^{-cn}\right)
\]
with all terms on the right taken at $r_{j+1}$. Start at $r_8$ with $M_p=O(n^{3p/5})$ for $p\le12$ by H\"older and Lemma~\ref{initial}. After $j$ steps in reverse order the exponent is at most
\[
 e_j(p)=\max(0,(3p-2j)/5),\qquad p\le12-j .
\]
Indeed decreasing the degree by one saves $3/5$ before reaching zero. Increasing it by one and multiplying by $n^{-1}$ saves $2/5$. These are the two largest contributions. At $j=6$ the exponent vanishes for $p\le4$.

\textbf{Step 3. Identify the two coefficients.}
At radius $r_1$, using the bounds at $r_2$, the equation for one factor gives $\EE_f\Xi(u)=\mathcal V(u,f)+O(n^{-1})$. For the two-factor equation the remaining single mean may be estimated at $r_2$ itself by the same identity using moments of degree two at $r_3$ (already bounded after five steps). Hence
\[
 \EE_f[\Xi(u)\Xi(v)]=\mathcal V(u,v)
    +\mathcal V(u,f)\mathcal V(v,f)+O(n^{-1}).
\]
The error holds for the separated factors on the contours in Step 1. Substitution into the one-factor equation at $r_0$ gives the stated $\mathcal D$ and the error $O(n^{-2})$. Smooth dependence follows from the boundary coordinates and the contour representation, differentiating the explicit coefficients on smaller tubes. We never differentiate the error estimate.
\end{proof}

\subsection{Why attraction between the two groups is allowed}
The Fourier representation produces a denominator involving pairs from opposite components. A sign check on each component alone would miss this term. We verify the full quadratic condition, allowing even variations that change the component masses.

\begin{lemma}[Strict quadratic inequality]\label{strict}
Let the two parameter intervals map to separated closed arcs of the unit circle whose union leaves an open gap. For the signed interaction of this section and every nonzero real signed measure $\delta$ of total mass zero on the parameter intervals, the quadratic form in Hypothesis 3.2 of \cite{bgk} for the interaction \eqref{bgkinput} below is strictly positive, possibly infinite.
\end{lemma}
\begin{proof}
In the reference scaling with $\beta=2$ and interaction order two, the two terms in the quadratic form add up to
\[
 -2\iint K(x,y)\dd\delta(x)\dd\delta(y).
\]
Indeed the regular correction completes the linear logarithm and the additive one-body terms integrate to zero because $\delta(1)=0$. Let $\lambda=Z_*(\epsilon\delta)$. This signed measure on the circle need not have total mass zero. The Fourier series of the circular logarithm has zero constant coefficient. Thus
\[
 -\iint\log|z-w|\dd\lambda(z)\dd\lambda(w)
 =\sum_{j\ge1}\frac1j\left|\int z^j\dd\lambda(z)\right|^2 .
\]
For finite energy this follows by first replacing the kernel by $-\log|1-rz\bar w|$, $r<1$, then sending $r$ to one. The inequality $|1-re^{it}|^2\ge r|1-e^{it}|^2$ controls the singular part. Equivalently, finite energy in the Fourier norm gives the identity by Abel smoothing. In the infinite-energy case the regular correction is bounded, and the original negative-log quadratic form is infinite.

Vanishing forces every nonconstant Fourier coefficient of $\lambda$ to vanish. By density of trigonometric polynomials $\lambda$ must be a constant multiple of uniform measure. It misses an open arc, so that constant is zero. The images are disjoint and each parametrization injective, hence $\delta=0$. This proves strictness even though one cross interaction is attractive.
\end{proof}

\subsection{How the fixed-field expansion is used}
The unweighted estimate \eqref{curv} compares neighboring particle counts. There is a subtlety for the hole models. Their natural scale $n=N-m$ changes with $m$, and rewriting the exponent in this scale changes the leading field too. We separate this variation from the invocation of the fixed-filling theorem.

\paragraph{Checking the hypotheses.}
Take $p$ groups of $n$ labels in the hole models and use the total size $pn$ in \cite{bgk}. On the chosen disjoint intervals use the interaction of order two
\begin{equation}\label{bgkinput}
 \mathcal T(x,y)=2K_{\rm reg}(x,y)+\{W(x)+W(y)\}/p.
\end{equation}
One half of the sum over all ordered pairs, including coinciding labels, supplies $n\sum W$, the regular pair term and the diagonal $r$. The singular part is the ordinary squared Vandermonde in parameter coordinates. For the moment problem use total size $N$, no leading field and two fixed counts $m,N-m$.

In the notation of \cite[Eq.~(1.3)]{bgk} the variables are labelled. The multinomial coefficient for a sum over fillings is absent. For the hole models their probability measure at equilibrium is $\sigma/p$, with each filling $1/p$. For moments it is $\sigma$ with fillings $s,1-s$. In particular the size in the prefactor of the expansion is the total number of variables. For Hypothesis 2.1 the intervals are compact, so confinement at infinity is vacuous. The prescribed integer counts satisfy the filling condition along every convergent parameter sequence. The strict energy inequalities below imply uniqueness on the corresponding mass class.

On each product component the regular kernel extends holomorphically to a small complex neighborhood, as required in Hypothesis 5.1. For a single circular arc the correction is the analytic logarithm of $\sin(t/2)/(t/2)$ near the real difference interval. For disjoint components the squared physical distance has a positive minimum and its real analytic logarithm extends locally to a common tube. The Green correction is $-\log(x+y)$ on a strictly positive interval.

At the anchor subtract the equilibrium level on each component by adding a constant to its leading field. This makes all levels equal in the unconstrained problem. The exponent change is deterministic for fixed counts, and is removed exactly. The strict exterior inequalities of Hypothesis 3.1 and the noncritical endpoints of Definition 2.6 are checked for each model below. For the circle with signs use Lemma~\ref{strict}. For the line and the circle with equal signs the planar image of a zero-mass variation still has zero mass. The Dirichlet identity then gives strict positivity by injectivity on the separated components. In the half-plane, apply the same argument to the difference with the reflected image and halve its energy. These checks address Hypothesis 3.2 on the whole union of intervals.

\paragraph{One anchor suffices locally.}
At one parameter value use \cite[Corollary 7.2, p.~37]{bgk} for two components. For a single component the one-cut specialization is explicit in the last paragraph of \cite[p.~6]{bgk}, following Theorem 1.1. The fixed-field expansion at $\beta=2$ has prefactor $(pn)^{pn+\gamma}$ for the hole models. Retaining through order $(pn)^{-1}$ in the log expansion and absorbing this last term into the remainder gives
\[
 \log Z_n(0)=n^2 J+pn\log n+c_1n+c_2\log n+c_3+O(n^{-1}).
\]
Terms such as $pn\log p$ have been absorbed into $c_1n$. To move along a short smooth parameter path $\gamma$, keep the walls and $n$ fixed and work in the original physical coordinates. Only $W$ varies. Differentiation of the finite integral and Lemma~\ref{loop} give
\begin{align*}
 \partial_\gamma\log Z_n(0)
 &=n\{n\sigma(\dot W)+\EE_0\Xi(\dot W)\}\\
 &=n^2\sigma(\dot W)+\mathcal D(\dot W,0)+O(n^{-1}).
\end{align*}
The first coefficient is the derivative of $J$, since the derivative of the maximizing measure has zero mass on each component and the first variation is constant there. One can also sandwich the increment of $J$ between the two evaluations of the field increment at the old and new maximizers. Integrating from the anchor proves the expansion with smooth coefficients and locally uniform error. This step needs no assertion about uniform remainders for an arbitrary varying interaction in \cite{bgk}.

For the moment integral the total size stays $N$. After balancing at a reference fraction, the field is fixed and only the filling fractions move. We use the smooth coefficients and the local uniformity stated in \cite[Corollary 7.2 and Lemma 7.1]{bgk}. The balancing constants contribute a linear expression in the counts and are subtracted. A finite cover gives the compact-uniform versions in both constructions.

\paragraph{Returning to elementary symmetric functions.}
In the hole models divide by $(n!)^p$. Stirling's formula cancels $pn\log n$ and leaves a multiple of $\log n=\log N+\log(1-s)$ whose $s$-dependent part is smooth. In the moment model division by $m!(N-m)!$ cancels $N\log N$ in the same way. The background tilt $\chi/N$ alone adds $(n/N)\sigma(\chi)+O(N^{-2})$ by integrating Lemma~\ref{loop}. Thus after restoring the deterministic factors described in the applications, the unweighted expansion takes the local form
\[
 \log E_m[0]=a_N-N^2F(s)+N F_1(s)+F_0(s)+O(N^{-1}).
\]
Here $a_N$ may depend on shape parameters held fixed across adjacent counts. Its second difference vanishes. This proves \eqref{curv} once the geometric identity $F''=2\kap$ is established.

For the tilt integrate the mean in Lemma~\ref{loop} along $f=\chi/N+\zeta g$, $0\le\zeta\le1$. The leading mean contributes $n\sigma(g)$ and $\int_0^1\zeta\,d\zeta=1/2$ gives the quadratic term. Since $n/N$ is bounded above and below,
\begin{equation}\label{tiltexp}
 \log\frac{Z_n(\chi/N+g)}{Z_n(\chi/N)}
 =n\sigma(g)+\tfrac12\mathcal V(g,g)+N^{-1}D_*+O(N^{-2}),
\end{equation}
where $D_*=\mathcal V(g,\chi)+(N/n)\int_0^1\mathcal D(g,\zeta g)\dd\zeta$ is smooth. In this formula the actual evaluation of $D_*$ is unnecessary. Its smoothness makes its increment $O(N^{-1})$ before multiplication by $N^{-1}$.

\section{Cauchy matrices and the half-domain}\label{cau}
This example has a reflecting boundary. We specify which half of the reflected geometry determines the width because doubling it would change the first correction.

Let $z$ be real analytic on $[0,1]$ with $z(0)\ge0$, $z'>0$, $t_i=(i+1/2)/N$, $x_i=z(t_i)$ and $d_i=z'(t_i)/N$. Consider
\[
 \left(\frac{\sqrt{d_id_j}\exp((b(x_i)+b(x_j))/2)}{x_i+x_j}\right)_{0\le i,j<N}.
\]
Write $\gamma=z_*dt$, $G(x,y)=\log|(x+y)/(x-y)|$ and suppose $(2G\gamma)''<0$ in the interior, with the regular one-band and quadrature hypotheses of \cite{grid,cauchy}. The particle measure $\nu_s$ minimizes $G[\nu,\nu]$ subject to $0\le\nu\le\gamma$ and mass $s$. The holes $\gamma-\nu_s$ occupy $[u,v]$ strictly inside the grid interval. 

\paragraph{The input from the grid analysis.} We use the complementary-minor reduction and relative quadrature of \cite[Sections 2--4]{cauchy}: up to an $O(N^{-2})$ log error the hole integral has $n=N-m$, $K=-G$, $W=2G\gamma/(1-s)$, volume $dx/(2x)$ and tilt $\chi/N-b$, where $\chi$ is the analytic node correction independent of $b$. The full weight contributes $\sum_i b(x_i)$. Grid factors outside the labelled integral are constant or linear in $m$ on the log scale, apart from the label factorial.

\paragraph{Determining the harmonic angle.} The unit response $\mu_s=\partial_s\nu_s$ has density proportional to
$((x^2-u^2)(v^2-x^2))^{-1/2}$. To check the constancy directly, differentiation of $G\mu_s$ in the interior gives a principal value with integrand $2y/(y^2-x^2)$ against $\mu_s(dy)$. The change $t=y^2$ reduces it to the arcsine transform
\[
 \operatorname{pv}\int_{u^2}^{v^2}
 \frac{dt}{(t-x^2)\sqrt{(t-u^2)(v^2-t)}}=0 .
\]
The Green potential $G\mu_s$ is constant on the slit and zero on the imaginary axis. Denote the value on the slit by $\kap$. Then $F=G[\nu_s,\nu_s]$ has $F''=2\kap$. The whole reflected annulus would have width $2\kap$. On a single bank take $\theta=\pi\mu_s([u,x])$. The response construction in Section~\ref{gas} now gives \eqref{dir} for $-b$ with the same squares as for $b$. The linear coefficient is $\nu_s(b)$ by midpoint summation, so \eqref{curv}--\eqref{tilt} follow. In the notation of \cite{cauchy} this identifies $\mathcal B=\mathcal E_s/2$ by uniqueness of the constant in the tilted log integral. For example, for $b(x)=4x$ it gives
\[
 \tfrac12\mathcal E_s=u^2+v^2-2v^2\,\mathbf E(m_*)/\KK(m_*),\quad
 \kap=\pi\KK(1-m_*)/\KK(m_*),\quad m_*=1-u^2/v^2,
\]
where $\mathbf E,\KK$ use the elliptic parameter. The width follows by integrating the field from $0$ to $u$ and normalizing the slit mass.

\section{Moment matrices and two kinds of edges}\label{han}
Let $H_{ij}=\int_0^1 x^{i+j} e^{b(x)}dx$ for $0\le i,j<N$. The Gram measure of $I+zH$ is normalized arclength on the unit circle plus $ze^b dx$ on the interval. Expanding both determinants gives
\[
 E_m[b]=\frac{1}{m!(N-m)!}\int|\Delta|^2
 \prod_{i\le m} e^{b(x_i)}dx_i\prod_{i>m}\frac{d\phi_i}{2\pi}.
\]
The two plates meet at $1$. To separate them we must locate the gap before invoking the continuous expansion.

\begin{lemma}\label{hankel}
Put $d\alpha=dx/(\pi\sqrt{x(1-x)})$. Choose $0<M_0<1$ by
\[
 (1-x)X^2+xX^4=M_0,\quad X>0,\qquad \int X\dd\alpha=s .
\]
The maximizing measure of masses $s,1-s$ is
\[
 d\rho=X\dd\alpha+\sqrt{(1-\sqrt{M_0}/|\sin(\phi/2)|)_+}\,\frac{d\phi}{2\pi}.
\]
\end{lemma}
\begin{proof}
\textbf{Step 1. Recover the measure from the two jumps.}
Monotonicity gives the unique parameter. Set $\mathfrak R^2=1+4M_0z/(1-z)^2$, taking $\mathfrak R(0)=\mathfrak R(\infty)=1$ in the two regions. Define $\mathsf H^2=(1-\mathfrak R)/2$ inside the circle and $(1+\mathfrak R)/2$ outside, with positive values of $\mathsf H$ along the negative real axis. Across the open gap away from 1 the signs of $\mathfrak R$ reverse and the two branches of $\mathsf H$ agree by continuation from the adjacent arc ends. On the upper bank $\mathsf H_+=-\ii X\sqrt{x/(1-x)}$. On the occupied circle both values are real with outer minus inner value equal to the square root in the statement. The jumps and integrable endpoint singularities therefore give
$\mathsf H(z)=z\int(z-y)^{-1}d\rho(y)$. Its limit at infinity fixes the total mass.

\textbf{Step 2. Determine the sign on the empty arc.}
The logarithmic potential $P$ is constant on each occupied plate by its tangential derivative. On the upper gap
$\partial_\phi P=-\Im\mathsf H=\frac12\sqrt{\sqrt{M_0}/\sin(\phi/2)-1}>0$.
Reflection handles the lower gap. This proves the variational inequality, including strict loss at $1$ for a circle particle. Strict concavity on differences of probabilities proves uniqueness.
\end{proof}

\subsection{Separating the two supports}
The two original integration sets touch. Cutting the circle inside the gap gives positive separation while retaining an entire neighborhood of each soft endpoint.

Locally in $s$ remove a closed subarc strictly inside the gap containing $1$ in its interior. The loss is relatively $O(e^{-cN})$. To see this before separation, truncate the logarithm from below for an upper bound, and apply Jensen under the normalized equilibrium components for a lower bound. The entropy and omitted diagonal terms cost $O(N)$, and the cutoff diagonal costs $O(N)$ at fixed cutoff. Compactness and uniqueness give probability $O(e^{-cN^2})$ outside a prescribed weak neighborhood. For typical remaining labels the insertion potential on the excluded arc has a uniform strict deficit by truncation. Jensen against a smooth probability on an interior occupied subarc bounds the denominator from below since its potential is continuous. Summing over labels finishes the estimate. Cutting at the soft endpoints themselves would not give this argument.

\subsection{Differentiate the two levels}
Apply Section~\ref{gas} with scale $N$, two positive signs, and angle shifted to a separate real interval. The fixed reference factor $(2\pi)^{m-N}$ is linear on the log scale. Both hard endpoints have positive inverse-root factors, the arc ends positive square-root factors. If $\ell_I,\ell_T$ are the two values of $P$, differentiation at interior points gives
\[
 F=-\rho^{\otimes2}(K),\quad F'=2(\ell_T-\ell_I),\quad
 F''=2\kap,\quad
 \kap=\frac{dr}{ds}\int_0^{\pi/2}\frac{du}{\sqrt{1-r^2\sin^4 u}},\quad r=\sqrt{M_0}.
\]
Indeed integrate $\partial_\phi P$ across the upper gap and differentiate, then put $\sin(\phi/2)=r\sin^2 u$. The signed unit transfer is $\partial_s\rho$. No endpoint atom appears at a moving soft edge. With $x=(1+\cos t)/2$ the inner angle is $\psi(t)=\int_0^t\partial_s X(x(v))dv$ by symmetry and flux. Thus $B(s)=\int b X\dd\alpha$ has $B'=b_0$, and \eqref{tiltexp} gives \eqref{tilt}.

\paragraph{Independent comparison.}
Write $U=X(1)\psi'(0)$ and $Y=\av{X\psi'\sin\psi\cot(t/2)}_t$ with normalized circular average. In log radius $r_0$ and angle $\psi$, the function $\mathsf H$ is real on the outer boundary and imaginary on the inner boundary apart from the pole $2U/(r_0+\ii\psi)$ at zero. Its real part has inner trace $2\pi U\delta_0$ and zero outer normal derivative. Hence
\[
 \Re\mathsf H=U+2U\sum_{j\ge1}
 \frac{\cosh(j(\kap-r_0))}{\cosh(j\kap)}\cos j\psi .
\]
Cauchy--Riemann gives the first sine coefficient of the inner imaginary part as $-2U\tanh\kap$. The sine removes the pole. Consequently $Y=U\tanh\kap$ and the log gap $\log((U+Y)/(U-Y))$ in \cite{moment} equals $2\kap$.

\section{Fourier blocks}\label{four}
Let $N$ consecutive rows and columns be taken from the unitary Fourier matrix of order $M\ge2N$. Multiply row $j$ by $e^{b((j+1/2)/N)/2}$. Set $a=\pi N/M$, $c=\cos a$, $\delta_{M}=2a/N$. Rotate the grid so the chosen roots $A$ are the midpoints of $I=[-a,a]$. Use $d\omega=dx/(2a)$ on the circle. This measure gives $I$ mass one. For $x\in I$ write $t(e^{\ii x})=\xi(x)=1/2+x/(2a)$, so that $t$ gives the row coordinate. Write $K_0(x,y)=\log|e^{\ii x}-e^{\ii y}|$.

The angular lattice is uniform, but its repulsion is measured by chords. Indeed the log of the ratio of a squared chord to a squared linear difference is
\[
 2\log\left|\frac{2\sin((x-y)/2)}{x-y}\right|
 =-(x-y)^2/12+O((x-y)^4).
\]
Its mixed derivative at coincidence is $1/6$. It cannot be a sum of a function of $x$ and a function of $y$. On a fine mesh the corresponding rectangular mixed difference is also nonzero. A change to stereographic coordinates makes the Vandermonde linear but destroys the uniform lattice. This explains the limitation of a direct substitution into \cite{bgg}.

\subsection{From marked particles to fixed counts}
For the full root set $\Omega$, Gram expansion in the complete set of rows gives
\[
 E_m[b]=M^{-N}\sum_{S\subset\Omega,\ |S|=N}|\Delta(S)|^2 e_m(w|_{S\cap A}),\quad w=e^b .
\]
Here $e_m$ is the elementary symmetric function. Extra unmarked particles in $A$ must be excluded before taking complements.
\begin{lemma}
Uniformly on the regular compacts, retaining only $|S\cap A|=m$ costs a relative $O(e^{-\gamma N})$.
\end{lemma}
\begin{proof}
\textbf{Step 1. Extend a marking.} On configurations with extra particles, $(\min w)e_m\le(m+1)e_{m+1}$ by extending every mark set. The total relative loss is bounded by $(m+1)E_{m+1}/((\min w)E_m)$. Newton's inequalities bound the ratio by $E_m^{1/m}$. 

\textbf{Step 2. Use the excess mass on the arc.} The uniform circle probability uniquely maximizes log energy with value zero. Any weak limit of the allowed configurations has mass at least $s$ on the closed limiting arc, strictly above $a/\pi$. There is therefore a uniform negative energy deficit by compactness. Truncation of the kernel from below gives the same upper bound with half the deficit for the off-diagonal energy for large $N$. The number of configurations and marks and the weights cost at most $e^{O(N)}$. Thus $E_m\le e^{-\gamma N^2}$.
\end{proof}

\subsection{Two regular bands}
At coefficient fraction $s=m/N$ put $d=1-s$ and $n=N-m$. Let $0<E<1-c^2$ and set
\[
 A_+=c+E/(1+c),\quad A_-=c-E/(1-c),\quad
 {x_H}=\arccos A_+,\quad {x_J}=\arccos A_- ,
\]
\[
 v_a(x)=\sin a\sqrt{|(\cos x-A_+)(\cos x-A_-)|},\qquad T=\int_0^{x_H} dx/v_a(x).
\]
The change of variables is useful only if both new densities remain strictly below the lattice capacity. The following formulas give this margin and the distance of each band from the endpoints of the selected arc.
\begin{lemma}\label{bands}
The equilibrium particle measure is $\nu_s=\omega|_I-\eta_H+\eta_J$. Relative to $\omega$ the holes and exterior particles have densities
\begin{align*}
 f_H(x)&=\pi^{-1}\arccos(E/(\cos x-c)-c),&& |x|\le {x_H},\\
 f_J(x)&=\pi^{-1}\arccos(c+E/(c-\cos x)),&&{x_J}\le|x|\le\pi ,
\end{align*}
and zero elsewhere. Choose $E$ by $\eta_H(I)=d$. Then $\eta_J$ also has mass $d$, and $\max f_H=1-{x_J}/\pi,\ \max f_J={x_H}/\pi$.
\end{lemma}
\begin{proof}
\textbf{Step 1. Match the two masses.} Both derivatives with respect to $E$ are $-1/(\pi v_a)$ on their respective bands. There are no endpoint terms. For
$R(z)=\sqrt{(z^2-1)(z-A_+)(z-A_-)}\sim z^2$
with cuts $[-1,A_-],[A_+,1]$, the jumps of $1/R$ give the Cauchy transform of $1/(\pi|R|)$ on the right cut and its negative on the left. Its total mass vanishes. Substitution $z=\cos x$ gives $\int_{x_J}^\pi dx/v_a=T$. Both masses vanish at $E=1-c^2$ and $ds/dE=T/(a\pi)>0$. At zero the particle probability is uniform. The maxima follow by evaluation at $0,\pi$.

\textbf{Step 2. Check the potential inequalities.} Let $P=K_0\nu_s$. The cosine image of $\partial_s\nu_s$ has transform $\pi/(T\sin a\,R(z))$. Averaging over $y,-y$ replaces the kernel by $\frac12\log(2|\cos x-\cos y|)$. Thus $\partial_sP$ is constant on each band and on ${x_H}<x<{x_J}$ satisfies
\[
 \partial_x\partial_sP=\pi/(2Tv_a(x))>0
\]
since $R<0$ in the gap. As $E$ increases, the gap expands. Integrating from the uniform case shows that $P$ is constant on each final band and strictly increasing in the intervening gap. Indeed the difference between two ordered points there has nonnegative derivative throughout and positive derivative for the last part of the path. This proves the constrained inequalities. Uniqueness follows by strict concavity. All edges are simple square-root edges in the two new densities.
\end{proof}
We obtain
\begin{equation}\label{width}
 F=-K_0[\nu_s,\nu_s],\quad F'=2(P({x_J})-P({x_H})),\quad
 F''=2\kap,\quad \kap=\frac{\pi}{2T}\int_{x_H}^{x_J}\frac{dx}{v_a(x)}.
\end{equation}
The levels can be differentiated at fixed interior points $0,\pi$. All three period integrals are smooth after parametrizing each cosine interval by an affine function of $\sin^2 t$.

\subsection{Localization before the change of variables}
The attraction in the two-group representation is harmless only after the bands have been separated. We therefore localize in the original configuration, where the pair interaction is repulsive everywhere. Write $U_H,U_J$ for small closed enlargements of the two bands contained strictly in the selected and exterior arcs respectively. Unwrap the exterior band about $\pi$. Choose these intervals locally independent of the parameters. Let the fixed-count law include the bounded real tilt.

First we need concentration at the scale of empirical measures. This estimate alone does not exclude an individual particle outside the band.
\begin{lemma}[Concentration on the full lattice]\label{gridconc}
For each fixed weak neighborhood of the equilibrium measure, the probability that $N^{-1}\sum_{z\in S}\delta_z$ lies outside it is $O(e^{-\gamma N^2})$. The estimate holds locally uniformly when the neighborhood is given by fixed tolerances on finitely many continuous tests centered at the corresponding equilibrium averages.
\end{lemma}
\begin{proof}
\textbf{Step 1. Upper bound.}
An interval of length $t$ contains at most $t/\delta_{M}+2$ nodes. Passing to weak limits, by testing slightly enlarged intervals, gives the density ceiling $1/(2a)$. In particular no atom can remain at either moving endpoint. Thus the fixed count passes to the limit as a mass constraint. Replace the logarithm by its maximum with $-B$. The normalized diagonal costs $B/N$, and the truncated energy is continuous in the empirical measure. First let $N$ tend to infinity and then increase $B$. By compactness and uniqueness in Lemma~\ref{bands} the limiting upper bound outside the neighborhood is strictly below the maximal energy. Otherwise a convergent subsequence of nearly maximizing configurations would yield a different maximizer. The number of configurations is at most $2^M$ and $M/N$ is bounded on the compact set. Tilting also costs at most an exponential in $N$.

\textbf{Step 2. A matching lower bound.}
Remove from the full selected arc the nodes nearest the mid-quantiles of the hole measure, each representing mass $1/N$. Add the nodes nearest the corresponding exterior quantiles. The bounds on the maxima in Lemma~\ref{bands} give a spacing at least $(1+\epsilon)\delta_{M}$ before rounding, for a fixed positive $\epsilon$. Rounding is injective in each group. The resulting configuration has the prescribed counts and converges to $\nu_s$.

To pass from a continuous test to logarithmic energy, order the other nodes by circular distance from each selected point. At most two can occur at each nonzero mesh distance. Consequently the part of the normalized absolute log sum at distances below $\delta$ is at most
\[
 \frac{C}{N}\sum_{j=1}^{\lceil C N\delta\rceil}\log(CN/j)
 \le C'\delta(1+|\log\delta|)+O(N^{-1}\log N).
\]
This tends to zero in the required order. The single configuration supplies the lower bound for the normalizing sum, proving the claim.
\end{proof}

We can now exclude one misplaced label with relative exponential precision. For the holes it is important to complement the entire root set first.

\begin{lemma}[Two walls]\label{walls}
Under the fixed-count law, except on an event of probability $O(e^{-\gamma N})$, all exterior particles lie in $U_J$ and every missing selected node lies in $U_H$.
\end{lemma}
\begin{proof}
\textbf{Step 1. Bound a numerator.}
Choose an exterior particle by uniform labelling within its group and condition on the others. For a free exterior node $x$ its conditional weight has logarithm $2\sum_y K_0(x,y)$ up to an additive constant independent of $x$. On the forbidden closed portion of the exterior arc the limiting potential is strictly below $P({x_J})$. Because this portion is away from the exterior band, and the inside particles may reach the common endpoint, we need a cutoff uniform even at that endpoint. The ceiling on the limiting density gives
\[
 \sup_x\int_{|x-y|_{\rm circ}<\delta}
 |\log|e^{\ii x}-e^{\ii y}||\,d\nu_s(y)
 \le C\delta(1+|\log\delta|).
\]
Truncation from below therefore preserves a fixed deficit. For all remainders sufficiently close to equilibrium the normalized log weight on forbidden nodes is at most $2P({x_J})-3\varepsilon$.

\textbf{Step 2. Bound the denominator on free sites.}
Fix a closed interval strictly inside the exterior band. The ceiling is slack there, so at least $c_0N$ nodes are vacant for every typical remainder. This follows by approximating the interval indicator with continuous upper bounds. Average the insertion log over those vacant nodes. For each fixed remaining particle the cost of removing the cutoff in this average is bounded by
\[
 C\delta(1+|\log\delta|)+O(N^{-1}\log N)
\]
by the neighbor count in Lemma~\ref{gridconc}. The averaged truncated potential is close to its limiting value uniformly over the candidate sites. Jensen's inequality gives a lower bound $\exp(N(2P({x_J})-\varepsilon))$ for the denominator. The numerator has at most $M$ terms. The deleted label changes each bounded normalized test by $O(N^{-1})$, so atypical remainders have probability $O(e^{-\gamma N^2})$. We may sum the resulting exponential estimate over all exterior labels.

\textbf{Step 3. Complement the full grid.}
For a subset $S$ of $N$ roots,
\[
 |\Delta(S^c)|^2=M^{M-2N}|\Delta(S)|^2.
\]
Indeed, multiplying $|(z^M-1)'|=M$ over each of $S$ and $S^c$ gives two products with identical cross factor. Dividing gives the formula. Inside the selected arc the weight on the complement is the reciprocal of the original weight, times a common factor. The limiting measure of the complement, still divided by $N$, is $\omega-\nu_s$. Its potential is $-P$ since $K_0\omega=0$. On the selected arc its density is exactly the hole density, with a strict ceiling margin and a strict exterior deficit. Steps 1 and 2 now apply to these labels, including the bounded reciprocal tilt. This proves both exclusions.
\end{proof}

\subsection{An exact cancellation in the single-site factors}
After localization the two groups are separated even at finite $N$. We next remove a derivative of a polynomial at one of its own roots. Leaving this derivative untreated can introduce a spurious field of order one.

\begin{lemma}[Weights on the opposite arc]\label{opp}
Let $H=A\setminus S$ and $J=S\setminus A$, so $|H|=|J|=n=N-m$. Write $\mathcal P_B(z)=\prod_{\xi\in B}(z-\xi)$. After extracting
\[
 \frac{|\Delta(A)|^2}{M^N}\prod_{\xi\in A} w(\xi)
\]
the remaining weight of the configuration is
\[
 M^{-2n}\frac{|\Delta(H)\Delta(J)|^2}{\prod_{\xi\in H,y\in J}|\xi-y|^2}
 \prod_{y\in J}|\mathcal P_A(y)|^2
 \prod_{\xi\in H}\frac{|\mathcal P_{A^c}(\xi)|^2}{w(\xi)} .
\]
Here $w(e^{\ii x})=\exp b(1/2+x/(2a))$ on the selected arc.
\end{lemma}
\begin{proof}
Removing the holes from the selected Vandermonde divides out all pairs touching a hole. The product of $|\mathcal P_A'(\xi)|$ over holes counts each pair of holes twice. Thus
\[
 \frac{|\Delta(A\setminus H)|^2}{|\Delta(A)|^2}
 =\frac{|\Delta(H)|^2}{\prod_{\xi\in H}|\mathcal P_A'(\xi)|^2}.
\]
Adding $J$ supplies its own squared Vandermonde and the squared interactions with $A\setminus H$. The latter are $\prod_{y\in J}|\mathcal P_A(y)|^2$ divided by the cross product in the denominator. Finally $\mathcal P_A \mathcal P_{A^c}=z^M-1$ implies
\[
 |\mathcal P_A'(\xi)|^{-2}=M^{-2}|\mathcal P_{A^c}(\xi)|^2,\quad \xi\in H .
\]
The tilt is the full selected product divided by the missing factors. Combining the identities proves the result.
\end{proof}

Each polynomial in Lemma~\ref{opp} is now evaluated on the opposite arc. In complex angular coordinates its real log squared modulus has a holomorphic continuation to a common tube around the wall interval. One continues $2\log|2\sin((x-y)/2)|$ from the real axis, choosing the branch real there. There are no nearby zeros of the opposite products. With $B_H=I^c$ and $B_J=I$ as angular intervals, the midpoint formula gives the two log fields
\begin{align}
 N V_i(x)+N^{-1}\chi_i(x)+O(N^{-3}),\qquad
 V_i(x)&=2\int_{B_i} K_0(x,y)\dd\omega(y),\notag\\
 \chi_i(x)&=-\frac a6[\partial_y K_0(x,y)]_{\partial B_i}.
 \label{fields}
\end{align}
The bracket is the value at the right endpoint minus that at the left. The coefficient comes from multiplying the midpoint correction $-\delta_{M}/24$ by two and using $\delta_{M}=2a/N$. The error is uniform on smaller complex tubes. There is no field of order one. We keep the exact fields until after quadrature.

\subsection{Replacing all lattice sums relatively}
Let $\epsilon_H=-1$ and $\epsilon_J=1$. Inside the walls the pair kernel is $K_{ij}=\epsilon_i\epsilon_jK_0$. A useful identity, valid for any pair of candidate measures $\eta=(\eta_H,\eta_J)$ of masses $d=1-s$, is
\[
 K[\eta,\eta]+\eta(V)=
 K_0[\omega|_I-\eta_H+\eta_J,\omega|_I-\eta_H+\eta_J]
 -K_0[\omega|_I,\omega|_I].
\]
This follows by expansion using $K_0\omega=0$. In the hole variables the two insertion levels are $\ell_H=-2P({x_H})$ and $\ell_J=2P({x_J})$. The inequalities of Lemma~\ref{bands} now say that each insertion potential is at most its band level throughout its wall interval. Thus the same equilibrium maximizes the left side even when no ceiling is imposed. Strictness of the quadratic inequality in Lemma~\ref{strict} proves uniqueness.

We shall change the reference measure one label at a time. An approximate identity for a typical single conditional density is useful only if the discarded configurations are negligible under both normalizations.
\begin{lemma}[Mixed measures]\label{mixed}
Round the walls to grid cell boundaries. For each of the $2n$ labels choose either $dx$ or $\delta_{M}$ times counting measure on the corresponding grid. With the exact fields and pair factors above, the normalized empirical measures of both groups divided by $N$ leave any prescribed weak neighborhood of $(\eta_H,\eta_J)$ with probability $O(e^{-\gamma N^2})$, uniformly in the choices.
\end{lemma}
\begin{proof}
For an upper bound use the bounded cross kernel and truncate the two singular self-interactions. The limiting maximization is now over all measures of the prescribed masses. In particular a continuous label needs no cap. The single-site fields divided by $N$ converge uniformly to $V_i$ by \eqref{fields}. The compactness proof of Lemma~\ref{gridconc} therefore applies without a node-count argument on the limiting measure.

For the lower bound assign each label a separate equilibrium mid-quantile. Round the discrete labels to their nearest grid sites. Let each continuous label range over an interval of radius $\delta_0 \delta_{M}$ about its quantile with $0<\delta_0<\min(1/4,\epsilon/4)$. A pair of quantiles of rank difference $j$ was separated by at least $(1+\epsilon)j\delta_M$. After the changes its separation is still at least $\epsilon j\delta_M$. Summing the short-distance loss as in Lemma~\ref{gridconc} proves convergence of the energy. The product reference volume costs $O(N\log N)$ in its logarithm. These bounds are independent of the assigned pattern of discrete labels. The rounding of the walls has no effect on this construction because the quantiles stay in the bands.
\end{proof}

The next step is where the slack in both densities enters quantitatively. We compare one conditional sum to its integral before normalizing a small determinant.
\begin{lemma}[Relative quadrature]\label{quad}
With the exact fields, replacing the $2n$ mesh sums of step $\delta_{M}$ by integrals inside the walls costs relative error $O(e^{-\gamma N})$. The rounded walls may then be returned to their original positions at the same accuracy.
\end{lemma}
\begin{proof}
\textbf{Step 1. Fix the other labels.}
On a common typical set of remaining configurations let $\mathcal I(z)$ be the insertion factor of a label of group $i$, as a function of complex angle. In a fixed strip it is analytic. The same-group factors continue as $4\sin^2((z-y)/2)$, while the reciprocal factors are regular by separation. Real zeros at occupied sites cause no difficulty. Jensen against a smooth probability on a fixed interior subinterval of the band gives
\[
 \int \mathcal I(x)\dd x\ge e^{N(\ell_i-\varepsilon_1)}
\]
for all sufficiently large $N$. The averaged logarithm is continuous in every other label. This lower bound is needed because the integral itself can be exponentially small.

\textbf{Step 2. Control the four sides.}
Choose a rectangle above the rounded wall interval with heights $\pm\delta$. The vertical sides retain a fixed strict deficit, by truncation and upper semicontinuity, for all sufficiently small $\delta$. On the horizontal sides continuous testing is legitimate at each fixed $\delta>0$. The real parts of regular terms change by $O(\delta^2)$ because their real restrictions are real valued. For the singular part divide out the analytic factor of the chord at zero. Its log increment is bounded in the equilibrium integral by
\[
 \|\eta_i'\|_\infty\int_{\mathbb R}\log(1+\delta^2/u^2)\dd u
 =2\pi\delta\|\eta_i'\|_\infty .
\]
Consequently
\[
 N^{-1}\log|\mathcal I(x\pm\ii\delta)|
 \le \ell_i+2\pi\delta\|\eta_i'\|_\infty+C\delta^2+\varepsilon_1 .
\]
Here $\eta_i'$ is density per unit angle. Let $\epsilon_0=1-2a\max_i\|\eta_i'\|_\infty>0$. First take $\delta$ small enough that $C\delta^2<\pi\delta\epsilon_0/(4a)$ and that the vertical deficit holds. Then take $\varepsilon_1$ smaller than both $\pi\delta\epsilon_0/(8a)$ and a quarter of the vertical deficit. Finally take the weak neighborhood small enough for these estimates. Compactness gives a common choice locally.

\textbf{Step 3. Apply residues.}
If $x_0$ is a grid point, the function $\pi\cot(\pi(z-x_0)/\delta_{M})$ has residue $\delta_{M}$ at each node. Its absolute value on vertical sides is at most $\pi$ by the half-step choice. On the horizontal sides it is $\mp\ii\pi+O(e^{-2\pi\delta/\delta_{M}})$. Integrating the product with $\mathcal I$ around the rectangle and dividing by $2\pi\ii$ gives the mesh sum. The two constant horizontal terms each give one half of the real integral after contour deformation, with exponentially small vertical errors. Relative to Step 1, the exponent per $N$ in the remaining horizontal error is at most
\[
 -\pi\delta/a+2\pi\delta\|\eta_i'\|_\infty+C\delta^2+2\varepsilon_1<0 .
\]
This proves an exponentially small relative error on the common typical set.

\textbf{Step 4. Remove the conditioning.}
The two adjacent mixed integrals have the same reference measure on all remaining labels. By Lemma~\ref{mixed} and deletion of one label, restriction to the common typical set loses a relative $O(e^{-\gamma N^2})$ for each of them. Integrating the conditional comparison there and restoring the discarded part gives a ratio $1+O(e^{-\gamma' N})$. Multiplying through $2n$ changes only the exponential constant. For the continuous law the thin strips between rounded and fixed walls have a uniform insertion deficit. The conditional argument of Lemma~\ref{initial} bounds their contribution exponentially.
\end{proof}

\subsection{Recovering the level}
Truncating \eqref{fields} now costs $O(N^{-2})$ in the log integral because there are $2n=O(N)$ labels and every term is positive. This error is distinct from the relative quadrature error. When we replace unordered sets by labelled sums of step $\delta_{M}$, the two factorials and the normalization $\delta_{M}^{-2n}M^{-2n}$ give the overall factor
\[
 \frac{|\Delta(A)|^2}{M^N}
 \exp\left(\sum_{\xi\in A}b(t(\xi))\right)
 \frac{(2\pi)^{-2n}}{(n!)^2}.
\]
All its dependence on the weight is displayed explicitly.

Use Section~\ref{gas} with $n=N-m$, $W=V/d$, $\sigma_i=\eta_i/d$ and $g=(-b\circ t,0)$. The single weight enters the hole component with a minus sign. In a neighborhood of any fixed regular parameter pair we may keep the angular wall intervals fixed. Neither the cross interaction nor the reference volume varies there. The leading fields vary smoothly with $a,d$ and have common analytic neighborhoods. These facts justify the parameter interpolation in Section~\ref{gas}.

The unweighted energy identity above and \eqref{width} give \eqref{curv}. For the shift, adding the full midpoint sum to $n\sigma(g)$ gives $NB(s)$ plus a smooth term of order $N^{-1}$ and an $O(N^{-3})$ error, where
\[
 B(s)=\int_I b(t(e^{\ii x}))\,d\nu_s(x).
\]
The reflection $z\mapsto1/\bar z$ exchanges the two banks of each slit. They therefore carry equal flux. Differentiation of the hole density gives the transfer law on the inner arc,
\[
 d\mu_s=\frac{dx}{2Tv_a(x)},\qquad
 \theta(x)=\pi/2+\frac{\pi}{2T}\int_0^x\frac{dy}{v_a(y)} .
\]
Thus $B'=b_0$. Since the sign of $g$ disappears in \eqref{dir}, the order-one term in \eqref{tiltexp} is $\mathcal E_s/2$. Theorem~\ref{ex} proves the Fourier assertion and completes the proof of Theorem~\ref{main}.

\section{A direct identity for the Fourier gap}\label{rectangle}
There is a separate way to check the factor two in \eqref{width}. It uses no eigenvalue asymptotics. On $0\le\theta\le\pi$ set
\[
 f=\cos x(\theta),\quad g=\cos p=E/(f-c)-c,\qquad 0\le p\le\pi .
\]
Write $\av{\cdot}$ for the average over this interval and set
\[
 K_*=\av{f+g},\qquad d_*=-\av{\sin x\cos\theta},\qquad u_*=\av{\sin p\sin\theta}.
\]
\begin{proposition}
The quantities in the gap formula of \cite{fourier} satisfy
\[
 \frac{K_*^2+d_*^2+u_*^2}{2d_*u_*}=\cosh\kap .
\]
\end{proposition}
\begin{proof}
\textbf{Step 1. Map the rectangle.} Let $\Lambda=\pi/(2T\sin a)$. On $0<\theta<\pi/2$,
\[
 \frac{d\theta}{df}=\frac{\Lambda}{\sqrt{(1-f^2)(f-A_+)(f-A_-)}} .
\]
The Schwarz--Christoffel integral maps the upper half-plane onto the rectangle with corners $0,\pi/2,\pi/2+\ii\kap,\ii\kap$ corresponding to $A_+,1,-1,A_-$. The height is precisely \eqref{width}. Equivalently the derivative has the four right-angle exponents, and integrating the real intervals gives the four straight sides. Reflect the inverse $f(z)$ across the vertical edges. It is even and $\pi$-periodic. The half-turn $z\mapsto\pi/2+\ii\kap-z$ induces the real fractional linear map $y\mapsto c-E/(y-c)$, since it takes $A_+,1,-1$ to $-1,A_-,A_+$ respectively. Thus $f$ and $g$ interchange with a minus sign under this half-turn.

\textbf{Step 2. Locate the pole and fix the sign of the residue.}
On the right edge, from its bottom upwards, $f$ runs first from $1$ to $+\infty$ and then from $-\infty$ to $-1$. The only point over infinity in a period strip is $z_0=\pi/2+\ii\beta$, where
\[
 \beta=\Lambda\int_1^\infty
 \frac{dy}{\sqrt{(y^2-1)(y-A_+)(y-A_-)}}.
\]
This is strictly between zero and $\kap$. Along the edge below $z_0$ the distance left in the imaginary coordinate is
\[
 \beta-\Im z
 =\Lambda\int_{f(z)}^\infty
 \frac{dy}{\sqrt{(y^2-1)(y-A_+)(y-A_-)}}
 = \Lambda/f(z)+O(f(z)^{-2}).
\]
Multiplying by $-\ii f(z)$ gives $\operatorname{Res}_{z_0}f=-\ii \Lambda$. If $\mathcal R(z)=\pi/2+\ii\kap-z$, then $g=-f\circ\mathcal R$. The minus sign and $\mathcal R'=-1$ cancel, so the residue of $g$ at $\ii(\kap-\beta)$ is also $-\ii \Lambda$.

\textbf{Step 3. Determine the constant mode.}
Take a rectangle of width $\pi$ with bottom on the real axis and vertical sides slightly shifted so neither pole lies on the contour. Integrals on the vertical sides cancel. The half-turn gives $(f+g)(\mathcal R z)=-(f+g)(z)$. Thus the top integral, with the boundary orientation, equals the bottom integral. The residue theorem gives
\[
 2\pi K_*=2\pi\ii(-2\ii \Lambda)=4\pi \Lambda,\qquad K_*=2\Lambda .
\]

\textbf{Step 4. Continue the sine.}
Define $S^2=1-f^2$, choosing $S=\sin x<0$ on the first half of the real period. The zeros at the two corners above $1,-1$ and all poles of the square are double. Schwarz reflection and the simple zero of $S$ at $\pi/2$ show that $S$ is even about zero, odd about $\pi/2$ and antiperiodic under translation by $\pi$. Below $z_0$ on the right edge, $S=+\ii\sqrt{f^2-1}$ because its real derivative at $\pi/2$ is positive. Therefore
\[
 \operatorname{Res}_{z_0} S
 =\lim_{z\to z_0}\frac{S(z)}{f(z)}\operatorname{Res}_{z_0}f
 =\ii(-\ii \Lambda)=\Lambda .
\]
On the first half of the upper edge the half-turn gives
\[
 S(t+\ii\kap)=-\sin p(\pi/2-t),\qquad 0\le t\le\pi/2 .
\]
The negative sign follows by continuation along the left edge, where $|f|<1$ and $S$ has no zero. Odd reflection about the midpoint gives the other half. Hence the cosine averages on the bottom and top are respectively $-d_*$ and $-u_*$. For example the top average is
$-(2/\pi)\int_0^{\pi/2}\sin p(\pi/2-t)\cos t\,dt=-u_*$.
The sine averages vanish by antisymmetry.

\textbf{Step 5. Eliminate the unknown pole location.}
The products $S(z)e^{\pm\ii z}$ are periodic. For the positive sign the upper horizontal integral acquires the factor $e^{-\kap}$ and the residue acquires $\ii e^{-\beta}$. For the negative sign the corresponding factors are $e^\kap$ and $-\ii e^\beta$. With positive contour orientation,
\begin{align*}
 \pi(-d_*+e^{-\kap}u_*)&=2\pi\ii \Lambda\,\ii e^{-\beta},\\
 \pi(-d_*+e^\kap u_*)&=2\pi\ii \Lambda\,(-\ii)e^\beta .
\end{align*}
Using $2\Lambda=K_*$ gives the two independently testable identities
\begin{equation}\label{twopoles}
 d_*-e^{-\kap}u_*=K_* e^{-\beta},\qquad
 e^\kap u_*-d_*=K_* e^\beta .
\end{equation}
Multiplying yields $2d_*u_*\cosh\kap-d_*^2-u_*^2=K_*^2$. Both $d_*,u_*$ are positive by their defining integrals. This proves the proposition.
\end{proof}

\section{Numerical checks and limits}\label{tests}
The checks address two different questions. First, does the annular coordinate reproduce the quantities obtained by other methods? Second, does the correction predict the size of the error at a finite index? The first set of checks does not use any computed eigenvalues.

\subsection{Three normalizations}
For a linear Cauchy grid $z(t)=a_0+t$ the following computation specifies the input to the comparisons. Put $c_0=a_0^2+a_0+1/2$, $R_0=a_0+1/2$. Use the moment parameter $m_0$ from \cite{cauchy}, determined by
\[
 u^2,v^2=c_0\mp\sqrt{R_0^2-m_0^2/4},\qquad
 \frac{ds}{dm_0}=\frac{\KK(1-u^2/v^2)}{\pi v},\qquad s(0)=0.
\]
This is a scalar inversion, independent of the weight. For one comparison we instead prescribe the two band endpoints directly.

To compute the older expression in \cite[Eq.~(3)]{cauchy}, let $\varpi(t)=(t-u^2)(v^2-t)$ and $d\alpha_2=dt/(\pi\sqrt{\varpi(t)})$ on the squared interval. Define
\[
 J_b(t)=-\frac{b(\sqrt t)-b_0}{4\sqrt t},\quad
 \mathcal B=-\frac12\int\varpi(t)b'(\sqrt t)
 \left(\int\frac{J_b(r)-J_b(t)}{r-t}\dd\alpha_2(r)\right)\dd\alpha_2(t).
\]
At coincidence we use $J_b'(t)$. A product rule with 300 arcsine nodes in each variable evaluates this integral. For the alternative computation, inversion of the cumulative mass gives
$x=v\,\mathrm{dn}(\KK(m_*)\theta/\pi\mid m_*)$ with the bank reversed. We used 4096 equispaced angles and frequencies $1$ through $149$ for \eqref{dir}.

\begin{center}\small
\begin{tabular}{@{}p{.46\linewidth}lrr@{}}
\toprule
Input & Quantity & Earlier formula & Annulus\\\midrule
Fourier, $M=4N,\ s=0.8$ & $\tau/2$ & 3.10893229 & 3.10893229\\
Hilbert, $s=1/2$ & $\tau/2$ & 1.65940806 & 1.65940806\\
Cauchy, $z(t)=0.2+t$, $s=0.6$, $b=\log(0.8+x)$ & $\mathcal B$ & 0.00780395 & 0.00780395\\
Cauchy, $u=0.8,\ v=1.3$, $b=4x$ & $\mathcal B$ & 0.12591183 & 0.12591183\\
\bottomrule
\end{tabular}
\end{center}
Here $\mathcal B$ in the annulus column is $\mathcal E_s/2$. In the third row $u=0.39327822$, $v=1.15123075$ and $\kap=2.03103197$. The fourth row is a separate endpoint test. The Hilbert row uses the interval $[0,1]$ with unit weight. The matrix is then both the moment matrix and the midpoint Cauchy matrix for $z(t)=t$, so the two equilibrium computations can be compared directly.

\subsection{Testing both residues}
Write $\rho=N/M$. The following comparison checks the constant mode and separately recovers the height of the pole. Here $\Lambda=\pi/(2T\sin a)$ as in Section~\ref{rectangle}. We compute $\beta_{\rm int}$ by the integral in Step 2 and solve each equation of \eqref{twopoles} for the height,
\[
 \beta_-=-\log\frac{d_*-e^{-\kap}u_*}{K_*},
 \qquad
 \beta_+=\log\frac{e^\kap u_*-d_*}{K_*}.
\]
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\rho$ & $s$ & $K_*$ & $2\Lambda$ & $\beta_{\rm int}$ & $\beta_-$ & $\beta_+$\\\midrule
0.25 & 0.80 & 1.56707625 & 1.56707625 & 1.989613 & 1.989613 & 1.989613\\
0.25 & 0.50 & 0.94742014 & 0.94742014 & 1.328844 & 1.328844 & 1.328844\\
0.40 & 0.70 & 1.26632569 & 1.26632569 & 1.206841 & 1.206841 & 1.206841\\
\bottomrule
\end{tabular}
\end{center}

The final product in Section~\ref{rectangle} does not test the value of $\beta$. We therefore evaluate $\beta$ by its own integral, using $y=1+t^2$ there. In the band integral we set $\cos x=1-(1-A_+)\sin^2 t$ to remove the endpoint singularity. The columns give absolute residuals for the constant mode and for the two equations in \eqref{twopoles}, in that order. All rows of this second table use $M=4N$.

\begin{center}\small
\begin{tabular}{rrrr}
\toprule
$s$ & $|K_*-2\Lambda|$ & first identity & second identity\\\midrule
$0.30$ & $1.1\,10^{-15}$ & $6.7\,10^{-16}$ & $2.0\,10^{-15}$\\
$0.50$ & $2.2\,10^{-16}$ & $5.0\,10^{-16}$ & $5.8\,10^{-15}$\\
$0.80$ & $2.2\,10^{-16}$ & $2.8\,10^{-17}$ & $0$\\
$0.95$ & $2.2\,10^{-16}$ & $1.1\,10^{-16}$ & $1.8\,10^{-14}$\\
\bottomrule
\end{tabular}
\end{center}
A displayed zero denotes floating-point cancellation. These are numerical diagnostics without certified rounding bounds.

\subsection{Comparison with individual Fourier levels}

For $w(t)=1+3t^2$ and $M=4N$, differentiating \eqref{dir} at $s=0.8$ gives $-0.13271188$ for $\partial_s\mathcal E_s/2$. For finite rows the correct evaluation point is $(k-1/2)/N$. The spectral shifts below are reused from the computations for \cite{fourier}, rounded to nine decimals before subtraction. The predicted coefficients use the equilibrium integrals alone.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$M/N$&$N$&$k$&$C_s$&$N(g_k-b_0)$&$N^2(g_k-b_0-C_s/N)$\\\midrule
4&40&32&$-0.129879$&$-0.129531$&0.01392\\
4&80&64&$-0.131280$&$-0.131079$&0.01615\\
4&120&96&$-0.131754$&$-0.131613$&0.01689\\
2&60&48&$-0.194936$&$-0.194082$&0.05125\\
3&60&48&$-0.143632$&$-0.143270$&0.02168\\\bottomrule
\end{tabular}
\end{center}
These numbers do not establish a nonzero second coefficient or its parity. In particular a single weight and three sizes cannot test oddness under $b\mapsto-b$. When a band approaches a wall, the constants in localization cannot be kept fixed. Multiple free filling parameters can also introduce a leading oscillatory shift, outside the scope of the present theorem.

\subsection{Diagnostics for the absolute expansion}
These tests concern the stronger coefficient hypothesis in Section~\ref{extract}. They do not enter the proof of Theorem~\ref{main}.

For Hilbert write $t=u^2/(1-u^2)$ in the Cauchy coordinates. The elliptic formulas give
\[
 \tau=2\pi\KK(t)/\KK(1-t),\qquad
 ds/du=2(1-2u^2)\KK(1-t)/(\pi(1-u^2)).
\]
Thus $t=1/2$ gives $u=1/\sqrt3$ and $s\simeq0.95911612$. The weight-two transformation under inversion gives $E_2(\ii)=3/\pi$. Using the Legendre relation to differentiate the period ratio gives $d\tau/dt=\pi^2/(2t(1-t)\KK(1-t)^2)$. Hence at this point Proposition~\ref{abs} reduces to
\[
 C_1=H'(s)-\frac{3\sqrt3\,\pi^2}{8\KK(1/2)^3}.
\]
Here $H$ is the constant-order free energy in that proposition. Our numerical quadrature for $H'$ gives $1.5560772$, hence $C_1\simeq0.5502810$. For reproducibility the nonmodular input used in this numerical comparison is
\[
 H'_{\rm test}=\frac{1}{12d}-d^{-2}\mathcal V[Q_{2G\gamma}]
 -\frac1{12}\int\left(\frac2x+\frac1{1-x}-\frac1{1+x}\right)d\mu_s,\qquad d=1-s .
\]
Here the contraction and field use the hole problem in Section~\ref{cau} with $z(t)=t$. The three terms correspond to the logarithmic normalization of the hole integral, the bias for the varying field, and the midpoint node correction. We use this as a numerical input only. Deriving the absolute normalization is outside the relative theorem.

The numerical test does not support an inversion law of the same form for the full normalized correction. For $y=\tau/(2\pi)$ inversion gives $E_2(\ii/y)+y^2E_2(\ii y)=6y/\pi$. Consequently the transformation applies to $-24(C_1-H')/F'''$ wherever $F'''\ne0$. Replacing that expression by $-24C_1/F'''$ gives a residual of about $-2.21$ at $t=0.3$ and $1-t=0.7$ in the same quadrature. As a check using finite spectra, at $N=100$ the nearest levels are 89 and 99. Their values of $N(\log\lambda_k+NF'(s_k)-\log(2\pi))$ are $-0.13899$ and $2.25495$, compared with $-0.13884$ and $2.31911$ at the actual midpoints. Rounding the dual fractions to indices destroys exact duality. The second level is also close to the bottom.

At $s=1/4$ a separate consistency test interpolates $\log E_{k+i}$ at $x=i+1/2$ for $-5\le i\le4$. Write $a_j$ for the coefficient of $x^j$ in this polynomial. Normalize odd Gaussian moments by the first moment, writing $r_p=2^{1-p}R_p$ at nome $\exp(2a_2)$. Put $r=r_3$. Expanding the root equation through cubic order in the odd perturbation, with $a_3,a_4,a_5$ counted at orders one, two, three, gives the diagnostic
\[
 a_1+a_3r+a_5r_5+a_3a_4(r_7-rr_5)
 +\tfrac16 a_3^3(r_9-3rr_7+3r^2r_5-r^4).
\]
Subtracting the leading log level and $C_1/N$ with $C_1\simeq-1.4509859736$, then multiplying by $N^3$, gives
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
\multicolumn{5}{c}{Two diagnostics from the same Hilbert spectra}\\[3pt]
$N$&50&70&90&110\\\midrule
Coefficient diagnostic &1.19640&1.20192&1.20410&1.20518\\
Direct level &1.19821&1.20270&1.20453&1.20546\\\bottomrule
\end{tabular}
\end{center}
Both rows are consistent with an extrapolated value near $1.207$. This tests the extraction algebra and does not predict a third-order free energy independently.

\section{What the estimate can be used for}
\paragraph{Counting above a threshold.}
Fix an absolute threshold $\varepsilon_N$ for eigenvalues. For singular values of a Fourier block use its square. In a regular window the decision at $k$ is made by the sign of
\[
 \log(\lambda_k[0]/\varepsilon_N)+b_0(s_k)+
 \partial_s\mathcal E_s(b)|_{s=s_k}/(2N)
\]
provided the distance to zero exceeds the error bound. If an absolute expansion is available, insert Proposition~\ref{abs}. In particular a leading action $S=F'$ must be evaluated at the midpoint, and the order-one unweighted prefactor also affects the count.

More precisely, let $m$ be the unweighted count and suppose the crossing stays in a regular compact. Put $r=\log(\lambda_m[0]/\varepsilon_N)$ and $s=m/N$. For each bounded integer $j$ the decision variable at $m+j$ is
\[
 r-j\tau(s)+b_0(s)+O(N^{-1}).
\]
The count moves by only a bounded number of places because the tilt is bounded by $\|b\|_\infty$ by minimax and the gaps have a positive local lower bound. Hence the displacement is $\lfloor (r+b_0(s))/\tau(s)\rfloor$ away from an $O(N^{-1})$ neighborhood of integer ties. This uses the mass derivative $b_0=B'$. For relative thresholds the change of the largest eigenvalue must also be supplied. The logarithmic index regime of \cite{paper18} requires a separate analysis.

\paragraph{Diffusion and observation.}
For rates $x_i>0$ and one sensor with real nonzero coefficients $c_i$, the infinite-time Gram matrix has entries $c_ic_j/(x_i+x_j)$. A diagonal sign change removes the signs. After a common scaling, the Cauchy result applies if the rates form the regular analytic grid and $c_i^2/d_i$ is a positive analytic weight. In the perturbed lattice and rod problems of \cite{paper24} and \cite{paper27}, vanishing sensor coefficients or irregular sampling require separate control. Removing invisible modes changes the grid.

\paragraph{Moments and sampling.}
The finite map taking the first $N$ moments against $x^i e^{b(x)/2}$ has the Hankel matrix as its row Gramian. Its log singular-value shift is half our answer. For the integrated operator in \cite{paper25}, a Volterra factor changes the Gramian. One needs a relative spectral comparison before transferring the estimate. Likewise the Fourier result applies to consecutive windows on a periodic grid. The sinc and nonuniform grids of \cite{paper28} require a separate limit or an independent quadrature estimate.

\paragraph{Finite observation time.}
For Laplace data the time cutoff replaces the infinite Gramian $C$ by $C-D_T C D_T$, with $(D_T)_{ii}=e^{-Tx_i}$. A sufficient condition to preserve the displayed precision is
$\|C^{-1/2}D_T C D_T C^{-1/2}\|=O(N^{-2})$
for both Gramians, by minimax. This condition can be stronger than necessary. The transition studied in \cite{paper30} and \cite{paper31}, with individual corrections in \cite{paper32}, is outside the fixed regular comparison. For discrete times of step $\delta$, as in the sampling problem of \cite{paper33}, put $r_i=e^{-\delta x_i}$ and $z_i=(1-r_i)/(1+r_i)$. The identity
$1/(1-r_i r_j)=(1+z_i)(1+z_j)/(2(z_i+z_j))$
gives a Cauchy reduction at infinite time. The transformed nodes, weights and finite cutoff still need the preceding checks.

\paragraph{Status and use of AI.}
ChatGPT assisted with derivations, computations, drafting and source checks. Claude reviewed the logic of the loop equation, moment iteration, signed quadratic inequality and field interpolation in Section~\ref{gas} of version 2, and of the marking, opposite-arc products, midpoint fields and quadrature in Section~\ref{four}. Claude also reviewed the perturbation argument, partial products, Proposition~\ref{quasi}, numerical diagnostics and applications in version 3.

Claude compared Hypotheses 2.1, 3.1, 3.2 and 5.1, Definition 2.6, Theorem 1.1 and Corollary 7.2 in \cite{bgk} with their use here, without reviewing the proofs in \cite{bgk} or checking \cite{multi,bgg}. Claude independently checked $K_*=2\Lambda$ and the pole height in Section~\ref{rectangle} numerically for three parameter pairs. The concentration constants, the proof of Lemma~\ref{bands} and the contour argument have not received independent line-by-line checks. These AI-assisted checks do not constitute formal verification or peer review.

\end{document}